\documentclass[11pt]{article}
\usepackage[margin=1.04in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\abs}[1]{\left\lvert#1\right\rvert}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}

\newcommand{\OO}{\mathcal O}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}

\newcommand{\lgp}{\log_{\phi}}
\newcommand{\mat}[1]{\begin{pmatrix}#1\end{pmatrix}}
\newcommand{\vect}[2]{\binom{#1}{#2}}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Res}{Res}
\newcommand{\bound}{2.759639}
\newcommand{\testexp}{2.759638997}
\hypersetup{pdftitle={The irrationality exponent of the reciprocal Fibonacci constant is less than 2.759639},pdfauthor={Ryan Matthew Casper}}
\title{The irrationality exponent of the reciprocal\\ Fibonacci constant is less than \texorpdfstring{\(\bound\)}{\bound}}
\author{Ryan Matthew Casper}
\date{December 21, 2026}
\begin{document}
\maketitle
\begin{abstract}
In our previous paper we proved that the irrationality exponent of
the reciprocal Fibonacci constant \(\sum_{j\ge1}1/F_j\) is less
than \(2.761839125\). We improve this bound to \(\bound\).
We use one rational approximation to the sum at many even indices
of a Fibonacci interpolation formula. Two consecutive remainders
at each index give a pair of integers after clearing denominators.
A recurrence for these pairs lets us impose simultaneous conditions
on two polynomials. We show that the matrix of these conditions
has a nonzero minor whose norm is divisible by large powers of
primes. We gain extra powers when a product in the recurrence
vanishes modulo a prime power although none of its factors
vanishes. A sufficiently good approximation would make
the norm too small to have all these divisors.
A Lean formalization proves the exponent bound and the eventual
lower bound for the error, uniformly over all integer numerators.
\end{abstract}

\section{Introduction}
Let \(F_0=0,\ F_1=1\), and \(F_{j+2}=F_{j+1}+F_j\). Write
\[
   \xi=\sum_{j=1}^{\infty}\frac1{F_j}
      =1+1+\frac12+\frac13+\frac15+\cdots .
\]
For irrational \(x\), let \(\mu(x)\) denote the supremum of the real
numbers \(w\) for which \(\abs{x-a/b}<b^{-w}\) holds for infinitely
many reduced fractions \(a/b\) with \(b>0\).

\begin{theorem}\label{thm:main}
The number \(\xi\) is irrational and \(\mu(\xi)<\bound\).
Moreover, for all sufficiently large positive integers \(b\) and every
\(a\in\ZZ\),
\[
                 \left|\xi-\frac ab\right|>b^{-\bound}.
\]
\end{theorem}

Andr\'e-Jeannin proved irrationality in 1989 \cite{andre}.
Pr\'evost treated a family of reciprocal recurrence series by Pad\'e
approximation \cite{prevost}. Matala-aho and Pr\'evost obtained
\[
     \mu(\xi)\le\frac{2\pi^2}{\pi^2-3}=2.8734127396\ldots
\]
by taking \(r=s=t=1\) in their estimate for Heine series
\cite[Theorem~1 and p.~291]{map}.
The same bound follows by specializing the common multiple in
their later paper on arithmetic progressions \cite{progressions}.
We give the calculation after \eqref{eq:primary}.

In our previous paper \cite[Theorem~1]{first} we obtained the
bound \(2.761839125\). We chose the interpolation polynomial to
make the first \(6m\) terms of a remainder vanish. After clearing
denominators we had a small linear form in \(1\) and \(\xi\)
for each \(m\).

Suppose \(u/v\) is a particularly good approximation to \(\xi\).
For any one of these forms we have
\[
      uQ-vP=v(Q\xi-P)-Q(v\xi-u).
\]
Increasing \(m\) improves our bound for \(Q\xi-P\), but
\(Q\) itself grows rapidly and multiplies the other error,
\(v\xi-u\). This limits what we can gain by choosing a single
\(m\) to suit \(v\).

The useful point here is that \(v\xi-u\) is the \emph{same}
in every one of these equations. We take all the even \(m\)
in a short interval and use the same fraction in each of them.
For each \(m\) we keep two consecutive remainders. After clearing denominators we have
two integers in place of \(uQ-vP\), and we can follow the pair
from \(m\) to \(m+2\) by a \(2\times2\) matrix, up to a scalar
(Lemmas~\ref{lem:rows} and~\ref{lem:step}).

We ask for a row of two polynomials whose value at each
sample annihilates the integer pair there. This gives one
linear equation per sample. Where a matrix product has rank
one, we can likewise annihilate both columns with one equation.
Together with conditions at zero and infinity these equations
give a rectangular matrix, with one column for each coefficient
of the two polynomials. Proposition~\ref{prop:rank} gives full
row rank. We select as many columns as there are equations
to obtain a nonzero determinant \(\Delta\).

Two features of this determinant are worth pointing out.
First, the matrices can be singular at two different steps
modulo a prime power. In the cases of Lemma~\ref{lem:pairs}
the product from the first singular step through the second is
the zero matrix modulo that power. In Section~\ref{sec:extra}
we divide out the factors already counted in
Section~\ref{sec:arith} and see what divisibility remains.

Second, we estimate some rows by expanding at zero and others
by expanding at infinity. The largest bounds in the two
expansions occur on overlapping sets of columns. Each term of
the determinant uses each column just once. In
Section~\ref{sec:overlap} we compute the resulting saving.
The two estimates for the absolute norm of \(\Delta\) then
contradict each other.

We work with the slightly smaller exponent \(\nu=\testexp\).
We will rule out arbitrarily large \(b\) for which
\(0<\abs{\xi-a/b}<b^{-\nu}\) for some integer \(a\).
By irrationality this gives \(\abs{\xi-a/b}\ge b^{-\nu}\) for every
\(a\) once \(b\) is large enough. Both conclusions of
Theorem~\ref{thm:main} follow since \(\nu<\bound\).

\section{Two consecutive remainders}\label{sec:rows}
We need two properties of the pair. The second error should be small
compared with the first, and the two forms should be independent.
We obtain both by varying just the last index of the interpolation
in \cite[Section~2]{first}. Put
\[
 \phi=\frac{1+\sqrt5}2,\quad K=\QQ(\sqrt5),\quad
 \OO=\ZZ[\phi],\quad x=\phi^{-1},\quad q=-x^2,\quad
 \tau=q^{-1}.
\]
Conjugation in \(K\) is denoted by a bar. All logarithms denoted by
\(\lgp\) are to base \(\phi\). We write
\(S_0=0,\ S_j=\sum_{i=1}^j1/F_i\), \(F_j!=\prod_{i=1}^jF_i\), and
\(\genfrac{[}{]}{0pt}{}{j}{i}_F=F_j!/(F_i!F_{j-i}!)\). The empty product is \(1\).

For integers \(a,h,t\ge0\) set \(c=a+2h,\ b=a+t,\ L=c+t\) and
\begin{equation}\label{eq:row}
 \begin{split}
 w_k&=(-1)^{k(k+1)/2-hk}\genfrac{[}{]}{0pt}{}{a+L-k}{a}_F\genfrac{[}{]}{0pt}{}{c}{k}_F,\\
 R(a,h,t)&=\sum_{k=0}^c w_k(1,S_{L-k}).
 \end{split}
\end{equation}
In this section \(a,b,c\) are row indices. Starting in
Section~\ref{sec:equations} they will denote fixed cutoffs.
For positive even \(m\), let \(R_m=(Q_m,P_m)\) be the matrix
with rows \(R(6m,m/2,m+i)\), \(i=0,1\), and columns \(Q_m,P_m\).
The vector of errors is \(E_m=Q_m\xi-P_m\).

\begin{lemma}\label{lem:rows}
The determinant of \(R_m\) is nonzero. For all sufficiently
large even \(m\),
\[
 \norm{Q_m}\le\phi^{193m^2/4+O(m)},\qquad
 0<\abs{E_{m,i}}\le\phi^{-49m^2+O(m)},\qquad
 \abs{E_{m,1}/E_{m,0}}\ll\phi^{-7m}.
\]
Here and below the norm of a vector is the maximum of its absolute
coordinates.
\end{lemma}

\begin{proof}
We recall the interpolation in \cite[Section~2]{first} with the
extra index \(t\). For \(i\le j\) put
\(\Delta(i,j)=F_{i+1}F_j-F_iF_{j+1}=(-1)^i F_{j-i}\)
and extend by antisymmetry. Then for \(N>L\),
\begin{equation}\label{eq:mom}
 \sum_{k=0}^{c}\frac{w_k}{F_{N-k}}=
 \frac{F_c!}{F_a!}(-1)^{Nh}
 \frac{\prod_{k=L+1}^{L+a}\Delta(k,N)}
      {\prod_{k=0}^{c}\Delta(k,N)}.
\end{equation}
Indeed, at \(z_j=F_{j+1}/(F_j+F_{j+1})\), the polynomial
\[
 \bigl(z^2-z(1-z)-(1-z)^2\bigr)^h
 \prod_{k=L+1}^{L+a}\bigl(F_{k+1}(1-z)-F_k z\bigr)
\]
takes the value \((-1)^{jh}\prod_{k=L+1}^{L+a}\Delta(k,j)/
(F_j+F_{j+1})^c\). Put \(H_i=F_i+F_{i+1}\).
Since \(z_j-z_i=-\Delta(i,j)/(H_iH_j)\), the nodes
\(z_0,\ldots,z_c\) are distinct. The \(k\)-th Lagrange polynomial
at \(z_N\) is
\[
 \left(\frac{H_k}{H_N}\right)^c
 \prod_{\substack{0\le i\le c\\i\ne k}}
             \frac{\Delta(i,N)}{\Delta(i,k)} .
\]
Multiply the interpolation formula by
\(H_N^c F_c!/(F_a!\prod_{i=0}^c\Delta(i,N))\). On the \(k\)-th
term the uncancelled factor in \(N\) is
\(1/\Delta(k,N)=(-1)^k/F_{N-k}\). Substituting the two products
of Fibonacci numbers at \(k\) gives \eqref{eq:mom}.

The first \(a\) moments on the right vanish. The error in
\eqref{eq:row} is the sum of the subsequent terms \(f_r(a,h,t)\)
obtained by putting \(N=L+a+1+r\), \(r\ge0\). The shift of each
tail by \(k\) is justified by \(F_j\ge\phi^{j-2}\) for \(j\ge1\).
Cancellation gives
\begin{equation}\label{eq:f}
 \abs{f_0}=\frac{F_c!F_b!}{F_{L+a+1}!},\qquad
 \frac{f_{r+1}}{f_r}=(-1)^h\frac{F_{a+r+1}F_{b+r+1}}
                              {F_{r+1}F_{L+a+r+2}}.
\end{equation}
For the two rows under consideration this last ratio is
\(O(\phi^{-m-1})\), uniformly in \(r\), by Binet's formula.
The ratio of the two initial terms, second to first, is
\((-1)^h F_{7m+1}/F_{14m+2}\). This proves the error estimates.
For the first column the difference between the sums of the indices
of the numerator and denominator factors in \(w_k\) is
\(48m^2+mk-k^2+6mi\), at most \(193m^2/4+6m\).
Replacing an index \(j\) by \(\lgp F_j\) costs at most \(2\) per
factor. Summing the weights gives the stated bound.

To check nonvanishing, suppress \(h\) and put
\(R_{a,t}=R(a,h,t)\), \(\epsilon=(-1)^{a+h}\), and
\(\epsilon'=(-1)^{L+h}\). The two row identities we use are
\begin{align}
 F_{a+1} R_{a+1,t}
   &=F_{a+L+2}R_{a,t+1}-\epsilon F_{b+1}R_{a,t},\label{eq:a1}\\
 F_{L+2} R_{a+1,t+1}
   &=F_{a+L+3}R_{a+1,t}+\epsilon'F_{c+1}R_{a,t+1}.\label{eq:a2}
\end{align}
They follow by comparing coefficients of \(Z^{L+1-k}\) and
\(Z^{L+2-k}\), respectively, in \(B_{a,t}(Z)=\sum_k w_k Z^{L-k}\)
with the indicated changes of indices. In \eqref{eq:a2} the
polynomial for \(R_{a+1,t}\) is multiplied by \(Z\). This does
not change its image under \(Z^i\mapsto(1,S_i)\), by the first
vanishing moment. In both comparisons cancel the common factorials
and use
\[
 F_{s+d}F_{s+k}-F_{s+d+k}F_s=(-1)^s F_dF_k.
\]
The two identities express the new adjacent pair by an invertible
matrix in the old pair. For \(a=0\) the difference of adjacent
rows is \((0,\sum_k w_k/F_{L+1-k})\), with second entry nonzero
by \eqref{eq:mom}. Their common first entry is also nonzero.
Indeed the finite binomial identity gives
\[
 \sum_{k=0}^c (-1)^{k(k+1)/2-hk}\genfrac{[}{]}{0pt}{}{c}{k}_F Z^k
   =\prod_{i=0}^{c-1}\bigl(1-(-1)^h\phi^{c-1}q^i Z\bigr).
\]
For \(c=2h\) none of the exponents \(c-1-2i\) is zero.
Evaluate at \(Z=1\) and induct on \(a\).
\end{proof}

\section{The common multiplier}\label{sec:multiplier}
We want one integer \(K_m\) to clear both rows of \(R_m\).
Clearing the partial sums separately would lose the factors
already supplied by the two Fibonacci binomial coefficients
in \eqref{eq:row}. As in our work on Lambert series
\cite[Sections~2 and~4]{casperlambert}, we first count the
multiplicities. Here we use the successive increments of the
Fibonacci least common multiple \cite[Section~4]{first}.
Write \(V_d=\lcm(F_1,\ldots,F_d)/\lcm(F_1,\ldots,F_{d-1})\)
with \(V_1=1\). A prime power first dividing a Fibonacci number
at index \(d\) divides \(F_k\) exactly when \(d\mid k\).
This follows from \(\gcd(F_i,F_j)=F_{\gcd(i,j)}\). Thus
\[
  F_k=\prod_{d\mid k} V_d,\qquad
  F_k!=\prod_{d\le k} V_d^{\floor{k/d}}.
\]
Put
\[
 \delta_m(d)=2\floor{7m/d}-\floor{6m/d}-\floor{8m/d},\qquad
 K_m=F_{8m+1}\prod_{\substack{d\le8m\\\delta_m(d)\le0}}V_d .
\]
Then \(K_mR_m\) is integral. In fact each binomial in
\eqref{eq:row} contributes a nonnegative number of copies of
\(V_d\). The two together contribute at least
\(\floor{b/d}+\floor{c/d}-\floor{a/d}-\floor{L/d}\),
by grouping \(a+L-k=b+(c-k)\) and \(L=k+(L-k)\).
This is \(\delta_m(d)\) on row zero. On row one it changes by
\({\bf1}_{d\mid 7m+1}-{\bf1}_{d\mid 8m+1}\).
The additional factor \(F_{8m+1}\) covers the possible loss
and the new last denominator.

Let \(P_d^*\) be the product of the full prime powers in \(F_d\)
whose primes first divide a Fibonacci number at \(d\).
The \(P_d^*\) are pairwise coprime. With \(\rho=3/\pi^2\),
\begin{equation}\label{eq:primary}
 \sum_{d\le y}\lgp V_d\sim \rho y^2,\qquad
 \sum_{d\le y}\lgp P_d^*\sim \rho y^2,\qquad
 \sum_{\substack{d\le y\\d\equiv2\pmod4}}\lgp P_d^*\sim\rho y^2/6.
\end{equation}
To see this, M\"obius inversion gives
\(\lgp V_d=\varphi(d)+O(\sum_{k\mid d}1)\), where
\(\varphi\) is Euler's totient. Summing the identity
\(\varphi(d)=\sum_{k\mid d}\mu_{\rm M}(k)d/k\) proves the first
estimate. Suppose \(p\mid V_d\) and the first index \(s\) of
\(p\) is less than \(d\). Then \(d=ks\) and
\(\ord_p F_d>\ord_p F_s\). By the addition formula
\[
 0\equiv F_{ks}/F_s\equiv k F_{s+1}^{k-1}\pmod p .
\]
Since \(p\nmid F_{s+1}\), we have \(p\mid k\), hence \(p\mid d\).
For each \(p\le y\) its entire log contribution to the prefix
least common multiple is at most
\(\max_{i\le y}\lgp F_i=O(y)\), where \(i\ge1\). Chebyshev's bound gives a
total loss \(o(y^2)\). Finally, if \(T(y)\) and \(T_e(y)\)
are the total and even totient sums, then
\(T_e(y)=T(y/2)+T_e(y/2)\). Hence \(T_e(y)\sim \rho y^2/3\),
and \(T(y/2)-T_e(y/2)\sim\rho y^2/6\).

This also gives the specialization of \cite{progressions}
to \(a=b=1\). Taking \(k=d-1\) in \cite[(25)]{progressions} gives every cyclotomic
factor of index \(2\le d\le n+1\). The single class modulo \(1\)
has representative \(\ell=1\), outside the range \(1\le\ell\le a-1\)
printed in (23). Including it gives \(M_F(1)=3/\pi^2\) by
\eqref{eq:primary}. With \(G_F(1)=1/2\), the estimate in \cite[(77)--(79)]{progressions}
gives \(2\pi^2/(\pi^2-3)\).

The omitted factors in \(K_m\) have \(\delta_m(d)=1\).
Writing \(m/d=j+s\), \(0\le s<1\), this says
\(v/7\le s<\min(v/6,(v+1)/8)\) for some \(1\le v\le6\).
Consequently
\begin{align}
 \lim_{m\to\infty}\frac{\lgp K_m}{m^2}
 &=\rho\left(64-\sum_{v=1}^6
  \left[\Psi(v/7)-\Psi\bigl(\min(v/6,(v+1)/8)\bigr)\right]\right)
   \label{eq:K}\\
 &<13.7819751873456019,\nonumber
\end{align}
where \(\Psi(u)=\sum_{k\ge0}(u+k)^{-2}\).
The tail with \(j\ge J\) costs \(O(m^2/J^2)\) by
\eqref{eq:primary}. For a rational check of the decimal, remove
the first \(64\) terms of \(\Psi(u)\) and put \(t=u+64\).
Use
\[
 \Psi(t)=\sum_{i=0}^{63}\frac{B(t,i+1)}{i+1}+\mathcal E,\qquad
 0\le\mathcal E\le B(t-1,65)/65,\quad
 B(t,i+1)=\frac{i!}{t(t+1)\cdots(t+i)}.
\]
This follows by expanding \(-\log z\) in powers of \(1-z\)
in the integral of \(z^{t-1}(-\log z)/(1-z)\) on \((0,1)\).
The same check uses \(\pi^2=6\Psi(1)\).

For a tested fraction \(u/v\), \(v>0\), write
\[
 Z_m=K_m R_m\binom{u}{-v}\in\ZZ^2,\qquad
 H=62.0319751873456019,\quad E=97.25-H.
\]
In particular \(K_m\norm{Q_m}\le\phi^{Hm^2+o(m^2)}\)
and \(K_m\norm{E_m}\le\phi^{-Em^2+o(m^2)}\).
This already proves irrationality. If \(\xi=u/v\), the nonzero
integer vector \(Z_m=vK_m E_m\) would tend to zero.
For a good approximation the identity we will use instead is
\[
             Z_m=vK_m E_m-(v\xi-u)K_m Q_m .
\]
The second term is the one in which all the samples share the
same small factor.

\section{Moving the pair by two indices}\label{sec:step}
We chose even indices so that moving from \(m\) to \(m+2\)
amounts to multiplying the argument \(X_m\) by a fixed number
\(\tau\). We now express the change in the two rows of \(R_m\)
as a matrix evaluated at \(X_m\). Define
\[
 X_m=\tau^{m/2},\qquad
 f_{k,t}(X)=\frac{\phi^t X^k-(-1)^t\phi^{-t}X^{-k}}{\sqrt5},
 \qquad \ell_{k,t}(X)=\phi^t X^k+(-1)^t\phi^{-t}X^{-k}.
\]
For even \(m\) these specialize to \(F_{km+t}\) and the corresponding
Lucas number, both multiplied by \((-1)^{km/2}\). Put
\[
 \mathcal P=\prod_{j=1}^{12}f_{6,j}\prod_{j=2}^{17}f_{8,j},\quad
 \mathcal C=\prod_{j=1}^{14}f_{7,j},\quad
 \gamma=X^{-6}(X^4-q)(X^4-q^3)(X^2+q)(X^2+q^2).
\]
\begin{lemma}\label{lem:step}
There is a matrix \(T\) over \(\OO[X,X^{-1}]\) with
\begin{equation}\label{eq:step}
 T(X_m)R_m=\frac{5^7\mathcal P(X_m)}
                   {\gamma(X_m)\mathcal C(X_m)}R_{m+2},
 \qquad
 \det T=5^{14}\ell_{1,1}\mathcal P/\gamma^2 .
\end{equation}
Put \(D(X)=X^{289}T(X)\). The four entries of \(D\) have
exponents in
\[
 \mat{[13,565]&[6,572]\\{[7,571]}&[0,578]} .
\]
Both extreme coefficients of \(D_{22}\) are nonzero,
\(\det D\) has order \(389\) and degree \(767\), and
\(D_{11},D_{22}\) are relatively prime in \(K[X]\). Also
\begin{equation}\label{eq:reciprocal}
              \overline T(1/X)=q^7 T(X).
\end{equation}
\end{lemma}

\begin{proof}
Write \(R_j=R(a,h,t+j)\). In addition to
\eqref{eq:a1} and \eqref{eq:a2}, we need the moves that increase
\(t\) or \(h\). They are
\begin{align}
 F_{L+2}R_2&=(F_{a+L+2}+(-1)^{a+h}F_{t+1})R_1
                 -(-1)^{a+h}F_{b+1}R_0,                    \label{eq:tmove}\\
 R(a,h+1,t+j)&=R_{j+2}+(-1)^h L_{c+1}R_{j+1}+(-1)^{c+1}R_j .
                                                               \label{eq:hmove}
\end{align}
Here \(L_j=\phi^j+(-1)^j\phi^{-j}\) is a Lucas number.
For the first identity eliminate the row at \(a+1\) using the
two earlier identities and use
\[
 F_{L+2}F_{b+2}+(-1)^{L-a}F_{c+1}F_{a+1}=F_{t+1}F_{a+L+3}.
\]
For the second, increasing \(h\) appends two outside factors to
the finite product in Lemma~\ref{lem:rows}. Their product is
\(1+(-1)^h L_{c+1} Z+(-1)^{c+1}Z^2\). At a fixed prefix index
the other Fibonacci binomial is unchanged.

The following calculation specifies \(T\) without listing its
coefficients. Start with the identity matrix and multiply on the
left, for \(j=1,\ldots,12\), by
\[
 \mat{-e y&l y\\-e z&l z+e f_{6,j}},\qquad
 e=(-1)^{j-1},\quad y=f_{8,j+1},\quad z=f_{14,2j+1},\quad l=\ell_{7,j}.
\]
At \(X_m\) this is the \(a\)-move times
\((-1)^{m/2}F_{6m+j}F_{8m+j+1}/F_{7m+j}\), since \(b=c\) and
\(F_{2c+2}=F_{c+1}L_{c+1}\). Denote the two rows of the product
by \(U_0,U_1\). For \(2\le j\le5\) compute
\[
 f_{8,12+j}U_j=(f_{14,24+j}+f_{1,j-1})U_{j-1}-f_{7,11+j}U_{j-2}.
\]
Set
\[
 B=\prod_{j=2}^5 f_{8,12+j}
    \mat{U_4+\ell_{7,13}U_3-U_2\\U_5+\ell_{7,13}U_4-U_3},
 \qquad T=\frac{5^7 B}{f_{7,13}f_{7,14}\gamma}.
\]
Equations \eqref{eq:tmove} and \eqref{eq:hmove} give the first
identity in \eqref{eq:step}. We will also use the undivided
matrix \(B\). Its scalar on the frame is
\(\mathcal P/\prod_{j=1}^{12} f_{7,j}\).

We clear the scalar denominators before multiplying the rows.
This keeps the calculation in Laurent polynomials until the
final division. Represent \(a+b\phi\) by \((a,b)\), with
\((a,b)(c,d)=(ac+bd,ad+bc+bd)\). In the recurrence use
\(V_j=U_j\prod_{i=2}^j f_{8,12+i}\), setting \(V_i=U_i\) for
\(i=0,1\). Multiply the last term of the recurrence for \(V_j\)
by \(f_{8,11+j}\) for \(j>2\), and by \(1\) for \(j=2\).
Thus only scalar divisions remain before the following check.
\begin{enumerate}
\item Form \(5^7X^{309}B\) using \(V_j\), restoring the
missing factors up to \(i=5\) on each row. Divide entrywise by
\(X^{20}f_{7,13}f_{7,14}\gamma\), starting at the highest
power. The four remainders vanish. The quotient is \(D\),
with integral coefficient pairs and the displayed support.
For each entry \(\sum_i d_iX^i\) the pairs also give
\(\overline{d_{578-i}}=q^7 d_i\) for \(0\le i\le578\).
This proves \eqref{eq:reciprocal}.
\item Subtract \(5^{14}X^{578}\ell_{1,1}\mathcal P\) from
\(\gamma^2(D_{11}D_{22}-D_{12}D_{21})\). All coefficients vanish.
The extreme exponents of \(\det D\) follow from the product.
\item Reduce the diagonal pair modulo \(71\) at \(\phi=9\).
The degrees are \(565,578\) and the monic Euclidean gcd is \(1\).
Thus the resultant is nonzero.
\end{enumerate}
In particular a fixed nonzero rational integer lies in
the ideal of \(\OO[X]\) generated by the diagonal entries.
The accompanying program \texttt{check.py} carries out these
polynomial multiplications and divisions over the indicated rings.
\end{proof}

\section{The interpolation equations}\label{sec:equations}
Suppose that the exceptional approximations in the introduction exist
at arbitrarily large denominators \(v\). Then \(\xi\notin K\). Indeed,
for \(\xi\) irrational in \(K\) we could clear a fixed denominator
and use the norm of \(u-v\xi\) to get
\(\abs{\xi-u/v}\gg v^{-2}\) when \(\abs{u/v-\xi}<1\).

We choose the scale of \(m\) before choosing the interval of
samples. At \(m=n+O(1)\) the two terms in the expression for
\(Z_m\) at the end of Section~\ref{sec:multiplier} are bounded by
\(v\phi^{-En^2}\) and \(v^{1-\nu}\phi^{Hn^2}\), apart from
factors of size \(\phi^{o(n^2)}\). We will remove \(J=\floor{jn}\)
Taylor coefficients from the part involving the first error.
At these samples this gives a factor of order
\(\abs{X_m}^{-J}=\phi^{-jn^2+O(n)}\).
We choose the scale so that the second bound is smaller than
the first by this factor to leading order. We take \(n\) to be the integer
part of \(\sqrt{\nu\lgp v/(H+E+j)}\), so that
\begin{equation}\label{eq:scale}
   \lgp v=(H+E+j)n^2/\nu+O(n).
\end{equation}
The positive constants \(j,l,r_0\) and the eight cutoffs below will
be specified in Section~\ref{sec:numbers}. Write
\[
 J=\floor{jn},\quad f=1-l,\quad g=1+r_0,\quad M=(l+r_0)/2,\quad
 S=M(f+g)/2 .
\]
\begin{samepage}
Our unknown is a row of polynomials \(A=(A_0,A_1)\) over \(K\),
of degree at most \(N\). We use three kinds of equations.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Where imposed & Number & What the row annihilates\\
\midrule
Zero and infinity & \(2J\) & Two truncated series\\
Roots of the moduli \(G\) & \(\sum_G\deg G\) & Images of rank-one products\\
Even \(m\) in \([fn,gn]\) & \(Mn+O(1)\) & The vector \(Z_m\) at \(X_m\)\\
\bottomrule
\end{tabular}
\end{center}
\end{samepage}

\subsection{Two Taylor expansions}
The direction of \(E_m\) is given by the ratio of its two entries.
We will see that the values of this ratio for all large even
\(m\) come from a single power series evaluated at \(1/X_m\).
This allows us to impose \(J\) conditions once and use them at
every sample. Set
\[
 D_\infty(y)=y^{578}D(1/y)=
    \mat{\alpha(y)&\beta(y)\\ \chi(y)&\delta(y)},\quad
 a_0=-\chi/\delta,\quad b_0=\det D_\infty/\delta^2,\quad
 c_0=\beta/\delta,\; L_*=389 .
\]
The three rational functions are regular at zero and have orders
at least \(7,L_*,6\), respectively. There is a unique series
\(W\in K[[y]]\) with zero constant term satisfying
\begin{equation}\label{eq:jet}
 W(y)=a_0(y)+\frac{b_0(y)W(qy)}{1-c_0(y)W(qy)} .
\end{equation}
This follows recursively, since each coefficient on the right uses
only earlier coefficients of \(W\). Equivalently \(D_\infty(y)\)
takes \((1,W(y))^t\) to a multiple of \((1,W(qy))^t\).
In particular, with \(\overline W\) denoting coefficientwise
conjugation, \(D(y)\) takes \((1,\overline W(y))^t\) to a multiple
of \((1,\overline W(\tau y))^t\). This uses \(\overline q=\tau\)
and \eqref{eq:reciprocal}.

The series \(W\) converges near zero in the first embedding and
\[
                  W(X_m^{-1})=E_{m,1}/E_{m,0}
\]
for all sufficiently large even \(m\). In fact on a small closed
disk where \(\abs{a_0},\abs{b_0},\abs{c_0}\le1/4\) the right
side of \eqref{eq:jet} is a strict contraction on the unit ball of
continuous functions holomorphic in the interior. The error ratios
obey the same backward recursion by \eqref{eq:step} and tend to zero.
At a fixed sufficiently large index, iterating from successively
later indices makes the difference tend to zero. Thus the ratios
agree with the analytic function on a tail.

For some integer \(D_0>0\), the coefficients satisfy
\begin{equation}\label{eq:coeff}
 D_0^{k+1}W_k\in\OO,\qquad
 \lgp\abs{W_k}\le O(k+1),\qquad
 \lgp\abs{\overline W_k}\le k^2/L_*+O(k+1).
\end{equation}
For the last two estimates expand the fraction in \eqref{eq:jet}
geometrically. A term is described by an ordered rooted tree.
A leaf contributes a coefficient of \(a_0\). A vertex with
\(s\ge1\) children contributes one coefficient of \(b_0\) and
\(s-1\) coefficients of \(c_0\). The orders of all these factors
are positive and sum to \(k\). For a rational function regular at
zero, a fixed integer to the power \(i+1\) clears its coefficient
of order \(i\), and both absolute values are at most exponential
in \(i+1\). This follows by geometric expansion of the denominator.
There are only exponentially many choices of the tree and the
positive orders, by parenthesis encoding and compositions of \(k\).
The remaining powers of \(q\) are units. At the other embedding
the shift at a child of order \(i\) contributes \(2i\) to the log.
If the child orders sum to \(t\), then \(t\le k-L_*\).
Induction gives a total contribution at most
\(2t+t^2/L_*\le k^2/L_*\), as required.

Put \(A^\vee(y)=y^NA(1/y)\). The first \(2J\) equations are
\begin{equation}\label{eq:taylor}
 A^\vee_0+W A^\vee_1\equiv0\pmod {y^J},\qquad
 A_0+\overline W A_1\equiv0\pmod {y^J}.
\end{equation}

\subsection{Remainders at the singular points}
We also want conditions that will give divisibility at the samples.
For this purpose we group the roots of the determinants of the
successive matrices into sets defined over \(K\). One equation at
each root will suffice. We give the lists first and then verify
that the products have rank one at the indicated roots.
Each line of Table~\ref{tab:moduli} has a slope \(k\), a sign
\(\sigma\), a cutoff \(z_\lambda\) and a set of allowed positive
integers \(r\). Take every \(r\) with \(s=r/k\le z_\lambda n\).
Use \(Q=\tau\) in a positive line and \(Q=q\) in a negative line.
In the table \([b,\epsilon]\) stands for
\[
                         X^{2k/b}-\epsilon Q^{r/b}.
\]
In every line of slope \(6\), when \(3\mid r\), divide this binomial
by \(X^{2k/(3b)}-\epsilon Q^{r/(3b)}\).
Call the resulting monic polynomial \(G\). Its constant term is a unit.
The last column is the mean sum of the degrees per unit increase in
\(s\), obtained by counting a full period of \(r\).
\begin{table}[ht]
\centering
\begin{tabular}{cccllr}
\toprule
\(\lambda\)&\(k\)&\(z_\lambda\)&allowed \(r\)&binomial&\(h_\lambda\)\\
\midrule
\(8^+\)&8&\(a\)&all&\([1,+]\) odd, \([2,-]\) even&96\\
\(6^+_1\)&6&\(b\)&all&\([1,+]\) odd, \([2,-]\) even&48\\
\(8^-\)&8&\(c\)&even&\([2,+]\) if \(4\nmid r\), \([4,-]\) otherwise&24\\
\(6^-\)&6&\(e\)&\(4\mid r\)&\([4,+]\)&4\\
\(1^+\)&1&\(U\)&all&\([1,+]\)&2\\
\(1^-\)&1&\(V\)&all&\([1,+]\)&2\\
\(2^+\)&2&\(z\)&\(r\equiv2\pmod4\)&\([2,-]\)&1\\
\(6^+_2\)&6&\(I\)&even&\([2,+]\) if \(4\nmid r\), \([4,-]\) otherwise&12\\
\bottomrule
\end{tabular}
\caption{The eight lists of remainders. Signs in brackets mean
\(\epsilon=1,-1\), respectively.}\label{tab:moduli}
\end{table}

For \(H_s=\floor{s/2}+2\), use the products
\begin{align*}
 U_h^+(X)&=T(X/\tau)\cdots T(X/\tau^h),\\
 U_h^-(X)&=\adj T(X)\cdots\adj T(\tau^{h-1}X).
\end{align*}
In each product a shorter product is a left factor of a longer one.
At every root of \(G\), \(U_{H_s}^\sigma\) has rank one. We spell
out the verification because some zeros of the determinant are double.

Use all lines except \(1^-\), with \(Q=q\) throughout. Take
\(t_0\le t<t_0+2k\), with \(t_0=2\) for \(k=8\) and \(t_0=1\)
otherwise, subject to the allowed residues. Write \(G_{\lambda,t}^0\)
for the resulting \(48\) polynomials. Factoring \eqref{eq:step}
gives
\[
 \det D=X^{389}\phi^{231}(X^2-q)(X^2-q^2)
                       \prod_{\lambda,t}G_{\lambda,t}^0 .
\]
One way to check this identity is to use
\(f_{k,t}=\phi^t X^{-k}(X^{2k}-q^t)/\sqrt5\) and cancel
\(\gamma^2\). For a check which also locates the singular steps, start with
\(P_i=1\) for \(4\le i\le51\). For each of the seven lines and
each allowed \(t\) in the indicated period, set
\[
              i=24t/k,\qquad P_i\gets P_i G_{\lambda,t}^0 .
\]
There are \(48\) multiplications. For each \(i\), division of
\(X^{48}-q^i\) by the resulting \(P_i\) has zero remainder.
The arithmetic check includes these divisions and the factorization.
Since \(X^{48}-q^i\) is squarefree, the factors
grouped in any one \(P_i\) have disjoint roots. The extra factors
\(X^2-q\) and \(X^2-q^2\) in the determinant repeat precisely the
slope-one factors in \(P_{24}\) and \(P_{48}\). Distinct indices
give disjoint sets of roots. If \(Y^{48}=q^i\) then
\((\tau^jY)^{48}=q^{i-48j}\). Thus even after a shift the
root determines \(i\bmod48\), hence \(i\) in \([4,51]\).
The two repeated factors give double zeros at a single step.

At a positive root take \(t\equiv-r\pmod {2k}\)
in the indicated range and shift the argument by
\(\tau^{-(r+t)/(2k)}\). At a negative root take
\(t\equiv r\pmod {2k}\) and shift by \(\tau^{(r-t)/(2k)}\).
Both give a root in the displayed factorization, using \(1^+\)
for \(1^-\). For instance \(6^+_1\) at \(r=3\) has
\(G=(X^{12}-\tau^3)/(X^4-\tau)\). Putting \(Y=X/\tau\)
gives \(Y^{12}=q^9\) and \(Y^4\ne q^3\) at its roots.
The removed factor is therefore the removed factor at \(t=9\).
In general the shifts preserve the binomial and its removed factor
up to units. These positions occur in the prescribed products.
Thus a root determines both the singular step and the factor
at that step. Roots of opposite signs have log radii of opposite
signs. Within one sign the step and factor determine the line
and \(r\), proving disjointness. At the singular step the diagonal
resultant excludes a zero matrix. These facts also hold in a
longer product of the same sign at the given root.

Choose an integer \(0\le t_G\le16\) so that
\(B_G=U_{H_s}^\sigma(1,t_G)^t\) is nonzero at every root.
Each root excludes at most one choice. Impose the \(\deg G\)
coefficient equations
\begin{equation}\label{eq:remainder}
                              A B_G=0\bmod G .
\end{equation}
Since the column spans the image at every root, this is equivalent
to \(A U_{H_s}^\sigma=0\bmod G\). For integral \(A\), monic division
gives both divisibilities over \(\OO\).

\subsection{The rational approximation}
For each even \(m\) with \(fn\le m\le gn\) add the equation
\begin{equation}\label{eq:tests}
                            A(X_m) Z_m=0 .
\end{equation}
These points are disjoint from the preceding roots, since
\(m\ge fn\) and all cutoffs are less than \(f\).
Let \(\mathcal R\) be the exact number of scalar equations, and put
\[
 D_+=\sum_{\lambda+} h_\lambda z_\lambda,\quad
 D_-=\sum_{\lambda-} h_\lambda z_\lambda,\quad
 R=2j+D_++D_-+M .
\]
Here \(\lambda+\) denotes the positive lines and \(\lambda-\)
the negative ones. Then \(\mathcal R=Rn+O(1)\).

\subsection{Independence of the equations}
There are \(2(N+1)\) coefficients at our disposal. We can take
\(N\) within a constant of half the number of equations. This
matters because we will pay for the degree \(N\) at every sample.
\begin{proposition}\label{prop:rank}
For all sufficiently large denominators in the assumed sequence,
the \(\mathcal R\) equations are independent for
\(N=\floor{(\mathcal R+578+2064)/2}\).
\end{proposition}
\begin{proof}
A solution and its shift have many zeros in common in the
following sense. At each sample for which the next sample is
still in the interval, both rows kill the same nonzero column.
Their determinant therefore vanishes there. The remainder and
Taylor conditions give further zeros with multiplicity. We first
have to show that the determinant does not vanish identically.

For any nonzero polynomial row \(A\) the polynomial
\[
                 \mathcal D_A(X)=\det\mat{A(X)\\ A(\tau X)D(X)}
\]
is nonzero. Otherwise remove the common factor of the entries of
\(A\) and use the matrix \(B\) of Lemma~\ref{lem:step}. By B\'ezout,
\(A(\tau X)B(X)=\lambda(X)A(X)\) for a Laurent polynomial
\(\lambda\) over \(K\). It is nonzero since \(B\) is invertible
over \(K(X)\). For either embedding \(\sigma\)
of \(K\) put \(e_m^\sigma=\sigma(A(X_m))E_m\).
The primitive row cannot vanish at \(X_m\). Thus
\(\sigma(A(X_m))R_m\) is a nonzero row over \(K\), by
Lemma~\ref{lem:rows}. Its value at \((\xi,-1)^t\) is nonzero
since \(\xi\notin K\). By the scalar formula for \(B\),
\[
 c_m e_{m+2}^\sigma=\sigma(\lambda(X_m))e_m^\sigma,\qquad
 c_m=\frac{\mathcal P(X_m)}{\prod_{j=1}^{12} f_{7,j}(X_m)}
        \in\QQ^\times,\qquad
 \lgp\abs{c_m}=116m+O(1).
\]
With this primitive row fixed, start beyond the zeros of
\(\lambda(X_m)\). A single positive integer \(D_A\) clears
all its values since \(X_m\) is a unit. Hence
\(\abs{N_{K/\QQ}\lambda(X_m)}\ge D_A^{-2}\).
Taking the product over \(\sigma\) and iterating from a fixed
even index yields
\[
        \lgp\prod_\sigma\abs{e_m^\sigma}\ge-58m^2-O_A(m).
\]
Here \(c_m\) occurs twice at each step and the sum of the even
indices up to \(m-2\) is \(m^2/4+O(m)\). Each specialization
of the fixed row \(A\) costs \(O_A(m)\) in the log.
Lemma~\ref{lem:rows} therefore gives the upper bound
\(-98m^2+O_A(m)\), a contradiction.

Now let \(A\) satisfy all the equations at degree \(a'\).
At a positive remainder root \(X\), the point \(\tau X\) occurs
in the same line at \(r+2k\), if still in range. In a negative
line the new index is \(r-2k\), provided it is positive.
Here \(H_{s+2}=H_s+1\) and \(H_{s-2}=H_s-1\) whenever
the respective shifts occur. The identities
\begin{align*}
 T(X)U_h^+(X)&=U_{h+1}^+(\tau X),\\
 T(X)U_h^-(X)&=\det T(X)\,U_{h-1}^-(\tau X)
\end{align*}
show that the two rows in \(\mathcal D_A\) kill the same nonzero
column at each retained point. The second identity suffices
even if \(\det T(X)=0\). At a sample other than the last, applying
\(D(X_m)\) to \(Z_m\) gives a nonzero scalar times \(Z_{m+2}\)
by \eqref{eq:step}, with the extra factor
\(X_m^{289}K_m/K_{m+2}\). Thus both rows kill \(Z_m\ne0\).
We lose at most \(16\) moduli of degree at most \(16\) in each
of the eight lines, and one sample. Since
\(8\cdot16^2+1\le2064\), at least \(\mathcal R-2J-2064\) distinct nonzero roots
are retained. The two identities for the formal series after
\eqref{eq:jet} give
\[
 \ord_0\mathcal D_A\ge J,\qquad
 \deg\mathcal D_A\le 2a'+578-J .
\]
For the second inequality reverse the determinant at degree \(2a'+578\).
Both rows of the reversal kill \((1,W)^t\) modulo \(y^J\),
the second up to the constant \(\tau^{a'}\).
These root counts force \(2a'\ge\mathcal R-2064-578\).

Let \(a'\) now be the least degree admitting a nonzero solution.
Dimension gives \(a'\le\floor{\mathcal R/2}\). At any degree \(b'\)
with \(a'+b'<\mathcal R\) every solution is proportional over
\(K(X)\) to the fixed minimal-degree solution. Indeed the
determinant of the two solutions has the
\(\mathcal R-2J\) finite roots, vanishes to order \(J\) at zero,
and has degree at most \(a'+b'-J\). Fix a nonzero \(c_*\in K\) outside
the sample points and the roots of the moduli. Evaluation at
\(c_*\) has rank at most one in this range, since all pairwise
determinants vanish. Its kernel is exactly \(X-c_*\) times
the solution space at degree \(b'-1\). Indeed this factor is
invertible modulo every \(G\) and nonzero at every sample.
It is a unit at zero and its reversal \(1-c_*y\) is a unit in
the other Taylor expansion. Thus the dimension increases by at most
one per degree from \(a'\) through \(\mathcal R-a'-1\), and by
at most two thereafter. At \(N\ge\mathcal R-a'\) it is at most
\[
       (\mathcal R-2a')+2(N-\mathcal R+a'+1)=2N+2-\mathcal R .
\]
The reverse inequality is automatic. The prescribed \(N\) satisfies
the required inequality since \(\mathcal R-a'\) is an integer
at most \((\mathcal R+578+2064)/2\).
\end{proof}

Choose any nonsingular \(\mathcal R\)-rowed square minor of this
system and write \(\Delta\) for its determinant. The remainder
coordinates are the coefficients modulo \(G\) in increasing degree.
We compare upper and lower bounds for
\[
              \mathcal L=\frac{1}{2n^3}
                      \lgp\abs{N_{K/\QQ}(\Delta)} .
\]
This is where we leave the problem of finding a polynomial row.
We only need the determinant. Any congruence satisfied by the
image of \emph{every} integral row gives information about the
columns we chose, and we never have to find a small solution
of the equations.

\section{Divisibility of the determinant}\label{sec:arith}
There are three sources of divisibility. Two moduli in the same
list, or in different lists of the same sign, give a resultant.
A sample can coincide with a root modulo a prime power. Finally,
two singular steps can give more divisibility than the resultant
accounts for. We treat the first two here. Sections~\ref{sec:pairs}
and~\ref{sec:extra} deal with the third.

View the equations as a map into a product of copies of \(\OO\)
and quotients \(\OO[X]/G\), clearing the Taylor coefficients by
a fixed integer to the power \(J\). The log of the resulting
change in the norm is \(O(n^2)\) by \eqref{eq:coeff}. Use the
remainder equations first, positive lists followed by negative
lists and in increasing \(s\) within each sign. Ties may be
broken in any order. Use the sample equations next and the Taylor
coefficients last.

For an integral map of full rank the index of its image divides the
index obtained using just the columns of our minor. The latter index
is the absolute norm of its determinant, by restriction of scalars
to \(\ZZ\). The index of the full image is the product of the
indices in successive output coordinates, each taken on the kernel
of all preceding coordinates. This follows from the exact sequence
given by projection onto the first coordinate and induction.
We group the coefficients of each remainder in a single coordinate.

It will help to keep track of the following quantities. We give the
counts to leading order.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Quantity & Meaning\\
\midrule
\(Mn\) & Number of even sample indices \(m\)\\
\(D_\sigma n\) & Number of roots of sign \(\sigma\)\\
\(m_\sigma(t)n\) & Number of these roots with \(s>nt\)\\
\(W_\sigma n^2\) & Sum of their radius parameters \(s\) over the whole sign\\
\(Rn\) & Order of the minor, \(2J+(D_++D_-+M)n+O(1)\)\\
\bottomrule
\end{tabular}
\end{center}
Here \(m_\sigma\) and \(W_\sigma\) are given explicitly below.
The parameter \(s\) is positive for either sign, with
\(\abs X=\phi^{\sigma s}\).

\subsection{Resultants within each sign}
For a modulus \(G\) let \(P_G\) be the product of all earlier
moduli of the same sign. For integral \(A\) in the preceding
kernel, \(P_G\) divides both entries of \(A U^\sigma_{H_s}\)
as Laurent polynomials. This follows by nesting, pairwise coprimality
over \(K\), and monic division. In the \(G\)-coordinate the image
therefore has index
\[
          \abs{N_{K/\QQ}(\Res(P_G,G))}\,\mathfrak i_G ,
\]
where \(\mathfrak i_G\) is the index after division by \(P_G\).
Indeed multiplication by \(P_G\) on \(\OO[X]/G\) has that first
index. Write \(u_+=\max(u,0)\) and set
\[
 m_\sigma(t)=\sum_{\lambda\sigma} h_\lambda(z_\lambda-t)_+,
 \qquad W_\sigma=\int_0^\infty m_\sigma(t)\,dt
             =\frac12\sum_{\lambda\sigma}h_\lambda z_\lambda^2.
\]
Two roots in distinct moduli of the same sign, at radii \(s,s'\),
contribute \(\abs{s-s'}+O(1)\) to the log of the absolute norm
of the resultant, using both embeddings. Indeed the second root
sets are the reciprocals of the first. The log radii lie on
\(\frac1{24}\ZZ\), and at equal radius distinct arguments differ by
a nontrivial \(48\)th root of unity. Thus the errors are uniform.
The normalized contribution of the resultants of sign \(\sigma\) is
\begin{equation}\label{eq:within}
 C_\sigma=\frac12 D_\sigma W_\sigma
       -\frac12\int_0^\infty m_\sigma(t)^2\,dt
\end{equation}
up to \(o(1)\). In fact the sum of \(\abs{s-s'}\) over unordered
pairs of roots is the integral over levels of the number above
the level times the number below it. At level \(nt\) the first
count is \(nm_\sigma(t)+O(1)\).

\subsection{Divisors of the sample values}\label{sec:samples}
Over \(K\) we kept the sample points separate from all the
roots. Modulo a prime dividing a Fibonacci number this separation
can disappear. We want to know when the condition at a root
already forces the sample value to vanish modulo a power of
that prime.
Throughout, the rank \(d\) of a prime \(p\) is the least positive
index with \(p\mid F_d\). Put \(e_p=\ord_p F_d\).
For \(p>5\), \(q\) has order \(d\) in the residue field at each
prime of \(\OO\) over \(p\), and also modulo \(p^{e_p}\), by Binet.
The residue field is split or quadratic and \(q\overline q=1\),
so \(d\) divides \(p-1\) or \(p+1\). In particular, for ranks
tending to infinity \(p\) exceeds any fixed constant.
At a bounded positive multiple \(td\), \(F_{td}\) has valuation
\(e_p\) once \(p>t\). All valuations below are normalized by
\(\ord_p p=1\).

For the list \(\lambda\) of slope \(k\) and sign \(\sigma\),
use the layers in Table~\ref{tab:layers} with \(0<\eta=\ell/k<1536\).
For each sample \(m\) take ranks \(d\) with
\begin{equation}\label{eq:ranks}
         km=\ell d+\sigma r,\qquad 0<r/k<n y_\eta(m/n).
\end{equation}
For instance, in the first layer of the \(8^+\) list the
relation is \(8m=d+r\). For a fixed \(m\) we are using ranks
just below \(8m\). In a negative list the ranks lie on the
other side of the corresponding endpoint. The width depends
on the list as well as on \(\eta\).
Section~\ref{sec:numbers} gives the widths and checks disjointness
of the rank intervals. Each width is at most its cutoff.
In the \(2^+\) line use only \(d\equiv2\pmod4\).

\begin{table}[!htb]
\centering
\begin{tabular}{cl@{\qquad}cl}
\toprule
list&layers \(\ell\)&list&layers \(\ell\)\\
\midrule
\(8^+\)&\(1\) or \(5,7\bmod8\)&\(1^+\)&all\\
\(6^+_1\)&\(1\bmod6\)&\(1^-\)&all\\
\(8^-\)&\(2\bmod8\)&\(2^+\)&odd\\
\(6^-\)&\(4\bmod12\)&\(6^+_2\)&\(2\bmod12\)\\
\bottomrule
\end{tabular}
\caption{Layers used for the sample values. In the first entry \(1\)
is a single layer.}\label{tab:layers}
\end{table}

The distance from \(\eta d\) towards \(m\) to the next distinct
point of the grids \(d\ZZ/6,d\ZZ/7,d\ZZ/8\) exceeds
\(\abs{m-\eta d}\) by a fixed positive multiple of \(n\).
For \(2^+\) only, omit the grid \(d\ZZ/7\) in this distance test.
We may omit bounded neighborhoods of all endpoints and crossings.
Since the number of layers is fixed, this costs \(O(n)\) in the log
per sample. The ranks in use satisfy \(d\asymp n\).

We claim that on the kernel of the remainder equations,
\begin{equation}\label{eq:samplediv}
                   A(X_m)Z_m\in\left(\prod_d P_d^*\right)\OO,
\end{equation}
the product being over the ranks selected at \(m\).
First, \(G(X_m)\equiv0\pmod {p^{e_p}}\) for the listed remainder.
Substitute \(X_m^2=q^{-m}\) in Table~\ref{tab:moduli}.
For the signed choices use \(q^{d/2}=-1\) for even \(d\).
For example in \(6^-\), \(r=\ell d-6m\) is a multiple of four,
and \(X_m^3/q^{r/4}=q^{-\ell d/4}=1\).
For \(6^+_2\), \(r=6m-\ell d\) is even. If \(4\mid r\),
then \(d\) is even and \(X_m^3/\tau^{r/4}=q^{-\ell d/4}=-1\).
Otherwise \(X_m^6=\tau^{r/2}\). The other tests use the same
identities. At slope six, \(3\mid r\) implies \(3\mid d\)
but \(3\nmid\ell\). The removed factor would imply
\(X_m^4=q^{-\sigma r/3}\), contradicting the order of \(q\)
even in the residue field. Thus \(A(X_m)\) annihilates the full
matrix product modulo \(p^{e_p}\).

For positive lists start at \(m-2H_s\) and for negative lists
start at \(m+2H_s\). Write \(m'\) for this starting index.
Write \(L=\min(m,m')\), \(R=\max(m,m')\) and put
\[
 \Gamma=\prod_{h=L,L+2,\ldots,R-2}\gamma(X_h),\qquad
 \Lambda=\prod_{h=L,L+2,\ldots,R-2}\ell_{1,1}(X_h),\qquad
 \Pi_k(j)=\prod_{i=kL+j+1}^{kR+j} F_i .
\]
Since the even number of factors in each run removes the signs,
\eqref{eq:step} gives the scalar \(c_F\) on the raw frame and
the determinant \(D_F\) of the forward product as
\[
 c_F=\frac{5^{7H_s}\Pi_6(0)\Pi_8(1)}{\Gamma\Pi_7(0)},\qquad
 D_F=\frac{5^{14H_s}\Lambda\Pi_6(0)\Pi_8(1)}{\Gamma^2}.
\]
Put \(\omega=\ord_p/e_p\). The valuations of the
scalars on the integral columns, forward and reverse, are
\begin{align*}
 \omega_\to&=\omega(c_F)+\omega(K_L)-\omega(K_R),\\
 \omega_\gets&=\omega(D_F)-\omega(c_F)+\omega(K_R)-\omega(K_L).
\end{align*}
The second formula follows by applying the adjugate to the
forward identity. We obtain
\[
\begin{array}{c|cc|ccc|cc|cc|cc}
 &K_L&K_R&\Pi_6&\Pi_7&\Pi_8&\Gamma&\Lambda&c_F&D_F&\omega_\to&\omega_\gets\\\hline
 8^+,6^+_1,6^+_2 &0&1&1^*&0&0^*&0&0&1&1&0&1\\
 8^-,6^-         &1&1&1^*&0&0^*&0&0&1&1&1&0\\
 1^+,1^-         &1&1&1&1&1&0&0&1&2&1&1\\
 2^+\text{ short}&0&1&1&0&1&1&1&1&1&0&1\\
 2^+\text{ long} &0&0&1&1&1&1&1&0&1&0&1
\end{array}
\]
Here the arguments of the \(\Pi_k\) are as in \(c_F\), and the
two starred entries are interchanged at slope eight.
We give the details. Up to the bounded omissions, a run contributes
one for each multiple of \(d\) in it. Only \(V_d\) can contribute
to \(K_L,K_R\) since all index quotients are bounded,
\(p\) tends to infinity and the two endpoint factors
\(F_{8L+1},F_{8R+1}\) are units. Thus \(\omega(K_h)\) is one
precisely when \(d\le8h\) and \(\delta_h(d)\le0\).

For example, at \(8^-\) the fractional part of \(\ell/8\) is
\(1/4\). Discarding the common integral period, the triples of
floors at \(L,R\) are \((1,1,1)\), \((1,1,2)\) in the order
\(6,7,8\). Hence \(\delta\) changes from \(0\) to \(-1\) and
only \(\Pi_8\) contains a multiple. The same calculation at
\(6^-\) uses the fraction \(2/3\). In the first line \(\delta\)
changes from \(1\) to \(0\) except at the single layer \(\ell=1\)
of \(8^+\), where \(8L<d\). At slope one all three multiples
occur in one step and \(\delta=0\) at both ends. In these three
lines \(\Gamma,\Lambda\) are units. Indeed a nonunit factor
would require \(2h+1\) or \(2h+3\) divisible by \(d\), or
\(q^{h+1}=-1\) or \(q^{h+2}=-1\) in the residue field.

For \(2^+\), \(d\equiv2\bmod4\) makes \(\ell d/2\) odd.
Both runs \(\Pi_6,\Pi_8\) cross a multiple in the step starting
at \(h=\ell d/2-1\). Here \(X_h^2+q\) and \(\ell_{1,1}(X_h)\)
each have valuation one, since \(q^{\ell d/2}=-1\bmod p^{e_p}\)
and \(\omega(1-q^{\ell d})=1\). All other factors of \(\Gamma,\Lambda\)
are units. Just to the left the floor triple is \((2,3,3)\)
after removal of periods. To the right it is \((3,3,4)\) up to
the next slope-seven point, then \((3,4,4)\) up to the next
slope-eight point. Thus \(\delta\) is \(1,-1,1\), respectively.
This verifies both lines for \(2^+\), including the extension
from \(\ell d/2+d/14\) to \(\ell d/2+d/8\).

Thus in every line except slope one the matrix carries \(Z_{m'}\)
to a unit times \(Z_m\). At slope one call the matrix \(B_1\).
It carries \(Z_{m'}\) to a scalar of valuation \(e_p\) times
\(Z_m\). Hence \(\adj(B_1)Z_m=0\bmod p^{e_p}\).
There is a single singular step, with a unit entry by the diagonal
resultant. Modulo \(p^{e_p}\) the matrix is therefore equivalent
to \(\operatorname{diag}(1,0)\). It follows that
\(\ker\adj(B_1)=\operatorname{im}B_1\). This proves
\eqref{eq:samplediv} also in the last remaining case.

\subsection{When one remainder does not suffice}
In some intervals the scalar in the transfer uses up the power
of \(p\) we obtain from a single remainder. We can still get
\eqref{eq:samplediv} if the product acquires two powers before
we divide by the scalar. We use the remainders of slopes six
and eight together. Which of the two singular steps comes first
depends on the parity of the period.
For \(0\le h<512\) define \(\eta_6,\eta_8,w_h\) by
\[
\begin{array}{c|ccc}
 h & \eta_6-h & \eta_8-h & w_h-h\\\hline
 \text{even}&1/3&3/8&3/7\\
 \text{odd}&2/3&5/8&5/7
\end{array}
\]
Put \(u_h=\min(\eta_6,\eta_8)\), \(v_h=\max(\eta_6,\eta_8)\)
and \(t=m/n\). Let \(L_h\) be the affine function with the
same values at \(f,g\) as
\[
     \max\left(\frac{t-I}{\eta_6},\,\frac{t-a}{\eta_8},\,\frac{t}{w_h}\right),
 \qquad\text{and put}\qquad U_h(t)=t/v_h .
\]
Keep \(h\) if \(L_h<U_h\) at both endpoints. By convexity we
may take all ranks in
\[
                       L_h(t)<d/n<U_h(t)
\]
with the usual bounded omissions. Thus \(v_h<m/d<w_h\).
The intervals for distinct \(h\) are disjoint. No center from
Table~\ref{tab:layers} lies in \([v_h,w_h]\). For even \(h\)
the layer at \(v_h\) is \(8h+3\), excluded from \(8^-\).
For odd \(h\) it is \(6h+4\equiv10\bmod12\), whereas \(6^-\)
uses \(4\bmod12\). A positive interval coming from below would
cross the slope-eight or slope-six point at \(v_h\).
Both grids enter the distance test even for \(2^+\).
A negative interval coming from above would cross the slope-seven
point at \(w_h\), which every negative list tests.

Use the remainders
\[
       r_6=6(m-\eta_6d),\qquad r_8=8(m-\eta_8d).
\]
They are positive, \(r_6/6\le In,\ r_8/8\le an\).
The two moduli from \(6^+_2,8^+\) vanish at \(X_m\) modulo
\(p^{e_p}\). Put \(\ell_k=k\eta_k\). Then
\(\ell_6\equiv2,10\bmod12\). For \(4\mid r_6\), \(d\) is even
and \(\ell_6/2\) is odd, giving \(X_m^3/\tau^{r_6/4}=-1\).
Otherwise \(X_m^6=\tau^{r_6/2}\). Since \(3\nmid\ell_6\), the
removed factor, if present, is a unit as before. At slope eight
\(\ell_8\) is odd, as required.

Put \(s=m-u_hd=\max(r_6/6,r_8/8)\). By nesting, each modulus
divides both entries of \(A U^+_{H_s}\). The moduli are coprime
over \(K\) and monic, so their product divides both entries over
\(\OO\). At \(X_m\) this gives divisibility by \(p^{2e_p}\).

Take \(R=m,\ L=m-2H_s\) in the scalar calculation. Then
\(u_h d-4\le L<u_h d-2\). After subtracting \(h(6,7,8)\)
the triples of floors at \(L\) and \(R\) are
\[
\begin{array}{c|cc}
 h & L & R\\\hline
 \text{even}&(1,2,2)&(2,2,3)\\
 \text{odd}&(3,4,4)&(4,4,5).
\end{array}
\]
There is no half-period between the endpoints.
Thus \(\Pi_6,\Pi_8\) each contribute one, \(\Pi_7,\Gamma\)
are units, and \(\omega(K_L)=0,\ \omega(K_R)=1\).
Thus \(\omega_\to=1\). Multiplying by the integral column
\(Z_L\) and dividing out the scalar of valuation \(e_p\)
leaves \(p^{e_p}\) in \(A(X_m)Z_m\).
This proves \eqref{eq:samplediv} with both sets of ranks.

Define \(\rho_0=3/9.86960440109<\rho\). By \eqref{eq:primary}
the samples contribute at least \(M\mathcal B+o(1)\) to
\(\mathcal L\), with \(\mathcal B=\mathcal B_0+\mathcal B_1\) and
\begin{equation}\label{eq:mass}
 \mathcal B_0=\sum_{\lambda,\ell}
   \frac{\rho_0}{c_\lambda\eta^2}\,
   \frac{1}{g-f}\int_f^g(2t y_\eta(t)-\sigma y_\eta(t)^2)\,dt,
 \qquad
 c_\lambda=\begin{cases}6&\lambda=2^+,\\1&\text{otherwise}.\end{cases}
\end{equation}
For the additional ranks take
\begin{equation}\label{eq:massplus}
       \mathcal B_1=\frac{\rho_0}{g-f}
        \sum_h\int_f^g\big(U_h(t)^2-L_h(t)^2\big)\,dt ,
\end{equation}
summing over the retained \(h\). Indeed for the first sum
the interval endpoints divided by \(n\) are \(t/\eta\)
and \((t-\sigma y_\eta(t))/\eta\). The prefix asymptotic is uniform
over these endpoints by compactness, and the even samples give a
Riemann sum. In \eqref{eq:samplediv} the index in \(\OO\) is the
square of the integer divisor.

\section{Products which vanish at two crossings}\label{sec:pairs}
Two singular matrices need not have zero product. In our case
we can sometimes show that the image of the first, carried
through all the intervening steps, lies in the kernel of the
second modulo \(p^{e_p}\). The whole product then vanishes.
We will use this to obtain extra powers in the remainder
equations themselves.

It is awkward to see the cancellation by multiplying the
matrices \(T\) in order. We can get to the same pair of rows by
changing the interpolation indices in a different order. This
lets us put the two factors responsible for the cancellation
where we can see them.

\subsection{Changing the path}
Temporarily let \(a,h,t,b,c,L\) denote row indices as in
Section~\ref{sec:rows}. Normalize a move of the pair of rows by the
ratio of the final to the initial value of \(F_a!F_{L+1}!\).
By \eqref{eq:a1}, \eqref{eq:a2} and \eqref{eq:tmove} the normalized
matrices for increasing \(a\) or \(t\) by one are
\begin{align*}
 M_a&=\mat{-\epsilon F_{b+1}F_{L+2}&F_{a+L+2}F_{L+2}\\
   -\epsilon F_{b+1}F_{a+L+3}&
   F_{a+L+3}F_{a+L+2}+\epsilon' F_{c+1}F_{a+1}},\\
 M_t&=\mat{0&F_{L+2}\\-\epsilon F_{b+1}&F_{a+L+2}+\epsilon F_{t+1}},
 \qquad \epsilon=(-1)^{a+h},\quad\epsilon'=(-1)^{L+h}.
\end{align*}
Two more moves keep \(L\) fixed. Increasing \(a\) and decreasing
\(t\) by one has first row \((-\epsilon F_t,F_{L+1})\)
and second row \((-\epsilon F_{b+1},F_{a+L+2})\), by
\eqref{eq:a1} and \eqref{eq:tmove} at \(t-1\).
Increasing \(h\) by one and decreasing \(t\) by two uses
\eqref{eq:hmove} with \(j=-2,-1\). Its only possible denominators
are \(F_b,F_{b-1}\), from solving \eqref{eq:tmove} backwards.

Start at \((6m,m/2,m)\) and finish at the triple for \(m+2s\).
Use \(4\mid m\), and replace \(F_{im+j}\) throughout by \(f_{i,j}(X)\),
and Lucas numbers in the same way. The product for any fixed path
between these triples is
\begin{equation}\label{eq:path}
 \left(\prod_{j=1}^{14s} f_{7,j}(X)\right)
 \left(\prod_{j=0}^{s-1}5^{-7}\gamma(\tau^j X)\right)U_s^-(X)^{\rm adj},
\end{equation}
where the superscript denotes the adjugate, so the last factor is
\(T(\tau^{s-1}X)\cdots T(X)\). Indeed the initial pair is
invertible, and the normalization telescopes by \eqref{eq:step}.
The identity holds at infinitely many \(X=\phi^m\), by taking the
initial \(m\) sufficiently large after fixing all the offsets.
This proves the rational function identity. In particular the
moves may be chosen by prescribing integer offsets from a local
starting value, even a half-integer.

\subsection{The local calculation}
Fix a sufficiently large rank \(d\) and a prime of this rank.
At each place of \(K\) above \(p\), work in the ring of integers
of a finite unramified extension of \(\QQ_p\), modulo \(p^{e_p}\).
In this quotient take a square root \(Z\) of \(q\) of order
\(2d\) and either solution of
\[
                  y^{-2}=Z^{2w},\qquad w\in\tfrac12\ZZ .
\]
These choices are possible by taking roots in the residue field
or a finite extension and lifting, since \(p\nmid 2d\).
At integer \(w\) call \(y=Z^{-w}\) the positive choice.
Multiplication of the argument by \(\tau\) advances the label by two.
At an argument of label \(m_0\), the factor \(f_{i,j}\)
vanishes if \(im_0+j\in d\ZZ\), and is a unit otherwise.
This follows from \(Z^d=-1\) and the order in the residue field.

A step starting at label \(m_0\) crosses the positions \(u\) with
\(6u\in d\ZZ,\ 1\le6(u-m_0)\le12\), and the positions \(v\) with
\(8v\in d\ZZ,\ 2\le8(v-m_0)\le17\). We use the shortest consecutive
product on \(w+2\ZZ\) containing the indicated steps. In particular,
we keep the step specified by \(2\le8(v-m_0)\le17\) even when
its right endpoint differs from the real crossing \(v\). At
cutoffs we discard a bounded number of labels so that the whole
step is present.
For example take \(u=d/6\), \(v=d/4\). On moving from
the initial label \(m_0\) to the final one we pass a zero
of \(F_{6m_0+i}\) at \(i=d-6m_0\) and a zero of
\(F_{8m_0+j}\) at \(j=2d-8m_0\). The path can be changed
so that both zeros occur in one \(M_a\). For the pairs
containing an integer multiple of \(d\) we will need a second
zero product because of the slope-seven factor in
\eqref{eq:path}. Positions in the lemma are in units of \(d\).

\begin{lemma}\label{lem:pairs}
The products of \(T\) crossing the following pairs vanish modulo
\(p^{e_p}\), at both choices of root. The same holds on reversing
the interval and using adjugates.
\[
\begin{array}{c|l}
 w&\text{pairs}\\\hline
 \tfrac12\ZZ &(1/6,1/4),\ (1/3,3/8),\
                      (5/8,2/3),\ (3/4,5/6)\\
 \ZZ+\tfrac12 &(2/3,3/4),\ (5/6,7/8)\\
 \ZZ &(7/8,1),\ (0,1/8)
\end{array}
\]
We may translate by an integer period, and in the nonintegral
case the simple pairs may also be translated by half a period.
\end{lemma}
\begin{proof}
Write \(m_0,m_1\) for the initial and final labels,
\(2s=m_1-m_0\). First take a pair on the first two lines.
Let \(u,v\) be the actual positions of slope six and eight,
respectively, in either order. Set \(i=6(u-m_0),\ j=8(v-m_0)\).
At fixed \(L\) increase \(a\) by \(i-1\), then increase \(t\)
by \(j-2\). The next \(M_a\) is zero. Indeed its two factors
\(F_{a+1},F_{L+2}\) vanish, as does \(F_{a+L+3}\) by addition
of the indices. Finish \(a\) and then \(h\) at fixed \(L\),
then finish \(t\). The possible denominator indices in these moves
run from \(8v-m_1\) to \(8v-m_0-1\). Those in the first product
of \eqref{eq:path} run from \(7m_0+1\) to \(7m_1\).
All are strictly half-integral in the nonintegral case. In the
integral case both intervals are contained between consecutive
multiples of \(d\), with lower multiples \(1,2,4,5\), respectively,
for the four pairs on the first line. A zero of \(\gamma\) requires
a common position of slopes six and eight, and none is present.
Thus all factors we have to cancel are units.

At an integer multiple of \(d\) one factor of slope seven vanishes.
We give paths with two separate zero products to allow for that
factor. In the following description indices are given by their
values on the local path. For instance at a move whose index \(a\)
has reached \(6d\), the affine expression for that index is
\(6m+6(d-m_0)\) before specialization. The signs are always
computed before specialization, with \(4\mid m\).

For \((7/8,1)\) we have \(J_0=7d-8m_0\in[2,17]\)
and \(m_1=d\) or \(d+1\). Choose \(\Delta_0=20\) or \(21\)
so \(d-\Delta_0\equiv m_0\bmod2\).
At fixed \(L\) increase \(2h\) to \(d-\Delta_0\), then \(a\)
to \(6d-1\). Increase \(t\) until \(L=7d-2\). Now \(M_a\)
is zero as above, with distinguished indices \(6d,7d\).
Increase \(t\) until \(L=8m_1\). Finish \(h\) and \(a\) at
fixed \(L\). The first changes in \(h\) use denominators strictly
between \(6d\) and \(7d\), since the final \(b\) there is
\(6d-J_0+\Delta_0\). The last changes in \(h\) use denominators
above \(7m_1\) and below \(8d\), ending at \(7m_1+2,7m_1+1\).

The long run of \(t\)-moves after the zero \(M_a\) gives the
second zero product. Since \(F_a\) vanishes there, Binet gives
\(F_{a+k}=A_* F_k\), with \(A_*=\phi^{6(d-m_0)}y_0^6\)
and \(y_0\) the initial argument. Here
\(A_*^2=q^{-6(d-m_0)}q^{-6m_0}=1\) in the quotient ring.
In particular \(F_{b+1}=A_* F_{t+1}\), and
\[
 M_t\binom{1}{A_*}=
 \binom{A_* F_{L+2}}
 {-\epsilon A_* F_{t+1}+(A_*F_{L+2}+\epsilon F_{t+1})A_*}
 = A_* F_{L+2}\binom{1}{A_*}.
\]
At \(t+1=d\) the first column is zero and the second lies on
this line. At \(L+2=8d\) the matrix kills the line. The two moves occur in this order at
\(L=8d-\Delta_0-1,8d-2\).

For the last pair translate to \((1,9/8)\). Now
\(m_0=d-1\) or \(d-2\), and \(8m_1\ge9d-1\).
At fixed \(L\) increase \(2h\) to \(m_1\), then \(a\) to \(6d-1\).
The first run ends at \(b=8m_0-m_1\), so the denominators
are strictly between \(6d\) and \(7d\) for large \(d\).
Increase \(t\) to \(L=8d-2\). Use the zero \(M_a\) with
indices \(6d,8d\), then increase \(t\) to \(L=8m_1\).
The line calculation applies at \(L=7d+m_1-1,9d-2\), respectively.
Finish \(a\) at fixed \(L\).

In either path the one vanishing factor of slope seven has unit
derivative in \(X\), by the binomial formula and \(p>7\).
At the simultaneous step the squared argument is \(q\) or \(q^2\),
so \(\gamma\) is again a unit. Differentiate \eqref{eq:path}
before specializing. Every summand on the path side still contains
a zero product. On the right only the derivative of the one factor
survives. This proves the two remaining assertions.
Taking adjugates gives the reverse products.
\end{proof}

\section{The extra powers in the remainder equations}\label{sec:extra}
Fix \(d,p,w,y\) as in Section~\ref{sec:pairs}. A vanishing
product at \(y\) might only tell us something we already know.
For example, if an earlier modulus of the same sign vanishes
there, we have already counted its contribution in the resultant
\eqref{eq:within}. We therefore divide out the earlier factors
before asking how much divisibility remains at \(y\).
One power in this section means \(p^{e_p}\).
We may delete fixed bounded neighborhoods of the
endpoints and of the finitely many specified subdivision points
of each interval of labels. These deletions cost \(O(1)\) powers
per rank and hence \(O(n^2)\) in the log of the norm.

\subsection{Division and evaluation}
Say that a modulus of list \(\lambda\) has center \(t\) at the
label \(w\) if
\[
                 r=\sigma k(w-t)>0 .
\]
For it to vanish at \(y\), it is necessary that \(kt=\ell d\)
for an integer \(\ell\), by the parent binomial of
Table~\ref{tab:moduli}. All tests in the table can be made modulo
\(p^{e_p}\). Indeed the ratios being tested are roots of unity
of order prime to \(p\) there. In particular a match in the
residue field gives a match to the full precision.
For a matching modulus \(G\), lift \(y\) to an exact root \(y_G\)
of \(G\) over the unramified extension. This is possible since
the parent binomial has unit derivative at \(y\). For a slope-six
quotient the removed factor and the quotient therefore have disjoint
root sets in the residue field.

Suppose that, on the preceding kernel, an entry of the divided
image at \(G\) must vanish to \(h\) powers upon evaluation at
\(y_G\). We mean here the value of the polynomial representing
the whole remainder coordinate after division by \(P_G\).
Count \(h\) for this root. For distinct roots of the same \(G\)
modulo \(p\), we can add the counts. Indeed over a splitting
unramified ring the evaluation map is an isomorphism, by the
Vandermonde determinant. The exponent of the index over a local
ring is the sum of the valuations of its elementary divisors
and is unchanged by unramified extension. Thus a total count
\(h_G\) at each place over \(p\) gives
\[
                   p^{2e_p h_G}\mid\mathfrak i_G .
\]
Here the residue degrees over \(p\) sum to two. Our choices work
at every place above \(p\). We sum over distinct roots only
within a given coordinate. Two different moduli may use the same
root since each estimate holds on its own preceding kernel.

We use the following four rules to count powers at a root.\label{sec:fourrules}

\begin{enumerate}
\item If the product from \(w\) to the charged center contains a
whole pair of Lemma~\ref{lem:pairs}, it gives one power at \(y_G\).
Disjoint pairs give one each, by factoring the product. We can
first remove any initial segment on the side next to the row \(A\).
In doing so, divide out the earlier moduli of the same sign with
\(H_{s'}\) at most the length of that segment. The resulting row
is integral by nesting and monic division. For example, to retain
a pair beginning a distance \(L\) from \(w\), remove
\(\max(0,\floor{L/2}-5)\) steps. Every remaining earlier modulus
meeting this root must then have its center in the retained
interval enlarged by a bounded amount, by the ordering in \(s\).
For large \(d\) the distinct centers on the grids in that interval
are separated by at least \(d/24\).
\item Suppose \(w\) is inside a pair \((t,t')\), and the positive
condition at \(t\) is available. Let \(L\) be the forward product
through \(t\) up to \(w\), and \(R\) the forward product from \(w\)
through \(t'\). Modulo \(p^{e_p}\), \(RL=0\) and \(L\) has just
one singular step, with a unit entry by Lemma~\ref{lem:step}.
Since \(\det L=0\), a unit pivot reduces \(L\) by invertible
row and column operations to \(\operatorname{diag}(1,0)\). Thus
over the quotient ring we have
\[
       \{v:vL=0\}=\{u\adj L:u\ \text{a row}\}.
\]
Now \(A(y)L=0\) and \(\adj L\adj R=\adj(RL)=0\), giving
\(A(y)\adj R=0\). This gives one power on the negative
side, also when there are further pairs to the right.
\item Ordinarily we will exclude all remaining earlier moduli
of the same sign at the selected root. If one with a different
center \(t'\) is present, it costs at most one power for the
intervals here. In fact, for slope \(k'\) and remainder \(r'\)
it divides \(X^{2k'}-q^{-\sigma r'}\).
At \(y_G\) the \(k\)-th power of \(y_G^{2k'}q^{\sigma r'}\)
is \(q^{kk'(t-t')}\). The exponent is a nonzero bounded
multiple of \(d\). The difference from \(1\) therefore has
valuation \(e_p\), by Binet. The same estimate applies to each
such modulus separately.
\item A special case saves even this cost. Suppose the earlier
modulus at an end of a pair is \(H_1\) from slope one, and the
product including that end first, in order from the row, is
\(L R\). Cut \(L\) at the prescribed length for \(H_1\) after
the initial segment of rule 1. It has just the one singular step.
For the integral row \(F\) left by that rule, \(Y=FL/H_1\)
is integral by monic division, since \(H_1\) is coprime to the
removed factors. Now \(H_1^2\mid\det L\) by the double zero in
Section~\ref{sec:equations}. Hence \(Y\adj L=F\det L/H_1\)
vanishes modulo \(H_1\). At \(y\), \(LR=0\) and \(L\) is
equivalent to \(\operatorname{diag}(1,0)\). Thus \(Y\) is in
the row space of \(L\) and \(YR=0\). This proves that the pair
still gives one power after division by \(H_1\).
\end{enumerate}

\subsection{Which roots occur}
Here are the residue tests we use. Write \(w\) as an integer or a
strict half-integer, the latter meaning \(w\in\ZZ+1/2\).
At integer labels put \(y=\epsilon Z^{-w}\) with \(\epsilon=\pm1\).

\begin{itemize}
\item At slope eight the remainder \(r\) has the parity of
\(\ell d\) and, for even \(r\), \(y^8/q^{-\sigma r/2}=(-1)^\ell\).
Thus \(8^+\) uses odd layers, and \(8^-\) uses the layers
\(2\bmod4\). For the latter, when \(4\mid r\) the extra test is
\(y^4/q^{r/4}=(-1)^{\ell/2}=-1\) for even \(\ell\).
\item At slope six the analogous ratio for even \(r\) is
\(y^6/q^{-\sigma r/2}=(-1)^\ell\). For \(3\mid r\) a root
removed by the cut has \(y^4=q^{-\sigma r/3}\), which forces
\(3\mid\ell\) by the order of \(Z\). The \(6^-\) cubic therefore
can occur in \(0\le t\le d\) only at \(d/3,2d/3\), and only at
integer labels. Indeed an odd layer fails the sign test, and at
an integral multiple of \(d\) the only possible cubic root at our
label is removed. At the two remaining centers the exact tests are
\[
\begin{array}{c|cc}
 &w\bmod2&\epsilon\\\hline
 d/3&d\bmod2&-1\\
 2d/3&0&+1
\end{array}
\]
by \(4\mid r\) and the value of \(y^3/q^{r/4}\).
For \(6^+_2\) at \(d/3\) with integer \(w\), if \(4\mid r\)
one needs the positive sign. For \(r\equiv2\bmod4\) either
sign works.
\item Slope one needs an integer label and center in \(d\ZZ\).
At such a center neither positive slope six list can meet the
same root. For \(6^+_1\) the sign fails and for \(6^+_2\)
a matching root would be removed by the cut. At slope two the
center must be a half-period modulo \(d\), since the allowed
remainder and sign give \(Z^{-2t}=-1\).
\end{itemize}

\subsection{One power from either side of a pair}
For a pair \(u<v\) in the next table take
\begin{equation}\label{eq:commonwin}
                 v-z_- n<w<u+z_+ n ,
\end{equation}
where \(z_+,z_-\) are the cutoffs of the indicated lists.
The entries in the first two columns are in units of \(d\).
Take both signs unless specified.
\[
\begin{array}{cc|cc|l}
 u/d&v/d&\text{positive at }u&\text{negative at }v&w\\\hline
 1/6&1/4&6^+_1&8^-&\ZZ\\
 1/6&1/4&6^+_1&8^-&\ZZ+1/2\\
 2/3&3/4&6^+_1&8^-&\ZZ+1/2\\
 5/8&2/3&8^+&6^-&2\ZZ,\ \epsilon=+1\\
 7/8&1&8^+&1^-&\ZZ
\end{array}
\]
Count one power at the negative modulus if \(w<v\), and at
the positive modulus if \(w>v\).
The tests above give the required memberships. On the third
line the positive remainder is odd. In the first three lines
the opposite positive list \(8^+\) at the right endpoint and
the negative cubic at the left endpoint are excluded. On the
fourth line \(6^+_1\) at \(2d/3\) fails the sign test, and
\(6^+_2\) there requires the negative choice, since \(w\) is even.
On the last line a remaining \(1^+\) at \(d\) is handled by
rule 4. There are no intervening centers. Thus rule 1 applies
outside the pair, and rule 2 inside it.

For example, take the first line and
\[
       \max(d/6,d/4-cn)<w<\min(d/4,d/6+bn).
\]
The charged modulus \(G\) has \(r=2d-8w\). The positive
modulus at \(d/6\) has \(r'=6w-d\). Both vanish at each
\(y=\pm Z^{-w}\), by the tests just given. The prescribed lengths
extend past the two crossings by at most four units of the label.
Thus the positive product \(L\) ends at \(w\), the forward
product \(R\) starts there, and \(RL=0\) modulo \(p^{e_p}\).
No initial segment is removed in this case. Both signs of the
remainder equations have been ordered so that the positive
condition is already in force. It gives \(A(y)L=0\), whence
\(A(y)\adj R=0\) by rule 2. No earlier negative modulus has
a center between \(w\) and \(d/4\) or meets this root at \(d/4\).
Consequently \(P_G(y_G)\) is a unit. Dividing by it still gives
zero modulo \(p^{e_p}\) at \(y_G\). Each of the two roots gives
one power after the resultant, so these two choices alone give
\(p^{4e_p}\mid\mathfrak i_G\).

For strict half-integers add the pairs
\((d/3,3d/8),(5d/6,7d/8)\), using
\[
                     v+an<w<u+bn .
\]
Both signs give \(6^+_1\) at \(u\), by odd remainder on the first
pair and odd layer on the second. A possible \(8^+\) at \(v\)
is outside its cutoff. Rule 1 again gives one power.

For another \(8^-\) contribution at \(3d/4\), take integer labels
\begin{equation}\label{eq:integerwin}
 3d/4-cn<w<\min(2d/3,5d/8+an)
\end{equation}
and exclude the positive choice at even \(w\). These choices
omit exactly the phase of the cubic at \(2d/3\). Use the pair
\((5d/8,2d/3)\), and use the \(8^+\) at its left endpoint
for rule 2 when needed. This gives one power.
In each list a center and remainder determine the label. Distinct
centers modulo \(d\) at fixed remainder give distinct root squares
since \(Z\) has order \(2d\). At equal centers the listed phases
are disjoint. This proves the required separation.

\subsection{Repeated powers and the two cubic roots}
At an integer label write \(\mathcal C_1,\mathcal C_2\) for the
choices that meet the negative cubic at \(d/3,2d/3\), respectively,
when the remainder is in range. Thus
\[
 \mathcal C_1=\{(w,-1): w\equiv d\pmod2\},\qquad
 \mathcal C_2=\{(w,1): w\equiv0\pmod2\}.
\]
Use \(\mathcal C_*\) for the remaining choices. Counting signs
per unit of length, the densities are \(1/2,1/2,1\).
Write \(E_1,E_2\) for the possible earlier \(8^-\) moduli at
\(d/4,3d/4\). Number the pairs in units of \(d\) as follows.
\[
\begin{array}{c|cccc}
 i&0&1&2&3\\\hline
 \pi_i&(0,1/8)&(1/6,1/4)&(1/3,3/8)&(5/8,2/3)\\[2pt]
 i&4&5&6&7\\\hline
 \pi_i&(3/4,5/6)&(7/8,1)&(2/3,3/4)&(-1/6,-1/8)
\end{array}
\]

Table~\ref{tab:powers} gives the remaining negative contributions.
The four rules on page~\pageref{sec:fourrules} allow us to use
whole pairs or a positive condition inside a pair, and account
for earlier factors and the exception for \(H_1\).
The lower endpoint for \(w\) is the center minus the cutoff
times \(n\). Put \(U_\circ=\min(d/8,Un)\). The last column gives
the total number of powers left at a root. Where several windows
apply to the same root at a fixed modulus, take the largest
count. In \eqref{eq:extra} we add one power for each increment
in this count.

\begin{table}[htbp]
\centering
\setlength{\tabcolsep}{3pt}
\begin{tabular}{ccccccc}
\toprule
List&Center$/d$&Choices&Upper end&Pairs&Earlier factors&Powers\\
\midrule
\(8^-\)&\(1/4\)&all integers&\(U_\circ\)&\(0,1\)&none&2\\
\(8^-\)&\(3/4\)&half&\(3d/8\)&\(2,6\)&none&2\\
\(8^-\)&\(3/4\)&half&\(-d/6\)&\(7,1,2,6\)&\(E_1\)&3\\
\midrule
\(6^-\)&\(1/3\)&\(\mathcal C_1\)&\(U_\circ\)&\(0,1\)&\(E_1\)&1\\
\(6^-\)&\(2/3\)&\(\mathcal C_2\)&\(3d/8\)&\(2,3\)&none&2\\
\(6^-\)&\(2/3\)&\(\mathcal C_2\)&\(d/8\)&\(0,1,2,3\)&\(E_1\)&3\\
\midrule
\(8^-\)&\(3/4\)&\(\mathcal C_*\)&\(3d/8\)&\(2,3\)&none&2\\
\(8^-\)&\(3/4\)&\(\mathcal C_2\)&\(3d/8\)&\(2,3\)&one cubic&1\\
\(8^-\)&\(3/4\)&\(\mathcal C_1,\mathcal C_2\)&\(d/8\)&\(0,1,2,3\)&\(E_1\), one cubic&2\\
\(8^-\)&\(3/4\)&\(\mathcal C_*\)&\(d/8\)&\(0,1,2,3\)&\(E_1\)&3\\
\midrule
\(1^-\)&1&\(\mathcal C_1,\mathcal C_*\)&\(2d/3\)&\(3,4,5\)&\(E_2\)&2\\
\(1^-\)&1&\(\mathcal C_2\)&\(d/3\)&\(2,3,4,5\)&\(E_2\), one cubic&2\\
\(1^-\)&1&\(\mathcal C_*\)&\(d/3\)&\(2,3,4,5\)&\(E_2\)&3\\
\(1^-\)&1&\(\mathcal C_1,\mathcal C_2\)&\(d/8\)&\(0,1,2,3,4,5\)&\(E_1,E_2\), one cubic&3\\
\(1^-\)&1&\(\mathcal C_*\)&\(d/8\)&\(0,1,2,3,4,5\)&\(E_1,E_2\)&4\\
\bottomrule
\end{tabular}
\caption{Negative powers, with \(w\) strictly below the upper end.
The two lines marked half use both signs on \(\ZZ+1/2\).
Use them also with the center, upper end, pairs and earlier center
all shifted by \(-d/2\), still on \(\ZZ+1/2\).}
\label{tab:powers}
\end{table}

For example, take a root in \(\mathcal C_*\) in the last row of Table~\ref{tab:powers},
with \(d-Vn<w<d/8\). The three pairs \(\pi_3,\pi_4,\pi_5\)
cost at most \(E_2\), leaving two powers. Adding \(\pi_2\)
costs no cubic and gives a third power. Adding \(\pi_0,\pi_1\)
costs at most \(E_1\) in addition, giving a fourth power. Here
rule 2 covers a start inside \(\pi_0\), and rule 4 covers a
division at the origin. The three nested tests give four powers
in total.

We verify the table. First consider \(\pi_0\). If \(w>0\)
use rule 2 with \(1^+\) at zero. If \(w<0\) remove the prefix
up to just before zero. The only earlier negative modulus that
can meet the root from there through the end of this pair is
\(1^-\) at zero. Rule 4 retains the power even when this
modulus occurs. For \(w<d/8\) the condition \(w<Un\)
in the positive case follows from the lower endpoints for the
three later centers. In fact the targets \(2d/3,3d/4,d\)
give \(d<24en/13,\ d<8cn/5,\ d<8Vn/7\), respectively,
and \(3e\le13U,\ c\le5U,\ V\le7U\).

When the first pair is \(\pi_2\), if \(w>d/3\) we have
\(w<3d/8\). On strict half-integers the positive modulus
at \(d/3\) is in \(6^+_1\) by odd remainder. At the translated
center \(-d/6\) it is in the same list by odd layer. We have
\(d<8cn/3\) and \(c\le9b\), giving the cutoff. At integer labels
we use \(6^+_2\). The choices here are in \(\mathcal C_2\)
or \(\mathcal C_*\), precisely the ones for which that positive
modulus meets the root. The cutoff follows from \(w-d/3<d/24\),
\(d<24en/7\) or \(d<8cn/3\), and \(e\le7I,\ c\le9I\).
For a first pair \(\pi_3\) at \(1^-\), if \(w>5d/8\)
we have \(w-5d/8<d/24\), \(d<3Vn\) and \(V\le8a\).
Thus \(8^+\) applies. These are all uses of rule 2 in the table.

After trimming, read off the remaining earlier centers from the
residue tests. On strict half-integers only \(E_1\) is possible
before \(E_2\) in the longer product, and it lies outside the
shorter product. For integer labels the cubic choices are disjoint,
so at most one earlier cubic can occur. In particular a root at
\(2d/3\) cannot meet the cubic at \(d/3\). For \(E_2\) the
first power on \(\mathcal C_2\) uses two pairs because of the
possible cubic at \(2d/3\). The earlier window
\eqref{eq:integerwin} excludes exactly these choices. For \(1^-\)
the six pairs beginning at zero give six powers before allowing for
\(E_1,E_2\) and the possible cubic. This leaves three powers
on \(\mathcal C_1,\mathcal C_2\) and four on \(\mathcal C_*\).

Now consider the third power at \(2d/3\). At the
lifted root \(x\) of the cubic put \(r=4d-6w,\ R'=2d-8w\).
Then \(x^{24}=q^{2r}\), while the earlier \(E_1\) divides
\(X^{24}-q^{3R'/2}\) in either parity of \(d\). At \(x\) the
latter has value \(q^{3R'/2}(q^{5d}-1)\), of valuation \(e_p\).
The four pairs, including the divided row at the origin, give
valuation at least \(4e_p\) before division by this earlier
factor. We retain at least \(3e_p\). Rule 3 gives the other
entries in the same way. The smaller intervals in each phase
are nested, and the distinct centers for each list are distinct
modulo \(d\). Thus the increments in the table can be added.

\subsection{The positive quadratics}
At center \(d/2\) take \(2w=d+4k+2,\ k\in\ZZ\), with both
signs and \(w<d/2+zn\). Then \(y^2=-q^{-(2w-d)/2}\), as
required for \(2^+\). The pair \((5d/8,2d/3)\) gives one power
for \(w>2d/3+bn\). For \(w>5d/6+bn\) include the second
pair \((3d/4,5d/6)\), giving two powers. Indeed, trim up to the
farthest pair from the charged center. Every other positive list
has cutoff at most \(b\), and in the interval retained the
only possible \(2^+\) is the charged modulus.

For even \(d\), lower the first threshold to \(2d/3+In\).
The possible slope six layers are \(3,4\), and both remainders
are even. At layer 4 the \(6^+_1\) sign fails. At layer 3
this list loses the root by the cut, since \(3\mid r\) and
\(y^2=-q^{-r/6}\). The remaining relevant cutoffs are at most
\(I\), since there is no slope one position here.

If \(d\equiv2\bmod4\), lower that threshold for the positive
choice to \(5d/8+an\). In this case \(2w\) is divisible by four.
At layer 3 the remainder is \(2\bmod4\) and
\(y^6=-q^{-r/2}\), excluding \(6^+_2\). At layer 4 the
remainder is divisible by four and \(y^3=q^{-r/4}\), excluding
the same list. The last possible slope eight center is \(5d/8\).
We still cross the full pair because the nonempty interval requires
\(d<8(z-a)n\), and \(z\le4a\) implies \(d/24<an\).

\subsection{Summing the powers}\label{sec:count}
For example, the interval in \eqref{eq:commonwin} for the first pair has
endpoints \(d/4-cn\) and \(d/6+bn\). Its length, when positive,
is \((b+c)n-d/12\). There are two choices of sign at each
integer label. This explains the width \(b+c\), the factor
\(12\) and the density \(2\) in the calculation below.

In general, for each \(d\) count labels with their signs and powers.
An interval of length \((nA-d/L)_+\) of density \(h_0\) contributes
\[
             \frac{\rho h_0 L^2 A^3}{3}+o(1)
\]
to \(\mathcal L\) after summation over \(d\). Indeed by
\eqref{eq:primary} the limit is
\(2\rho h_0\int_0^\infty t(A-t/L)_+\,dt\).
Multiply by \(1/3\) or \(1/6\) if the ranks are restricted
to even \(d\) or \(d\equiv2\bmod4\), respectively.
For example the five lines of \eqref{eq:commonwin} have densities
\(2,2,2,1/2,2\) and \(L=12,12,12,24,8\). In
\eqref{eq:integerwin} we subtract \((an-d/24)_+\)
from \(((a+c)n-d/8)_+\), both at density \(3/2\).
For the second integer power at \(d/4\) the difference is
\(((c+U)n-d/4)_+-(Un-d/8)_+\), at density two.
Here \(c\ge U\). In \eqref{eq:integerwin} we require \(c\ge2a\)
for that expression without further clipping. These inequalities
hold for our parameters. At \(d/3\) we use
\[
            ((e+U)n-d/3)_+-(Un-d/8)_+
\]
at density \(1/2\), since \(3e\ge5U\).

The first two lines of \eqref{eq:extra} count the simple pairs
through \eqref{eq:integerwin}. The next four count, in order,
the first \(8^-\) group, the \(6^-\) group, the integer
\(8^-\) group at \(3d/4\), and the \(1^-\) group in
Table~\ref{tab:powers}. For example the shorter \(6^-\)
interval at \(2d/3\)
has \(L=24/13\), giving \(\tfrac{96}{169}e^3\). In the last
two groups the entries with upper end \(d/8\) have combined
density two in each group. A lower bound for the extra contribution
is \(\rho_0\mathcal P_0+o(1)\), where
\begin{align}
 \mathcal P_0={}&288(b+c)^3+96(a+e)^3+\tfrac{128}3(a+V)^3
  \notag\\
 &+768(b-a)^3+32(a+c)^3-288a^3\notag\\
 &+\tfrac{32}3(c+U)^3-\tfrac{128}3 U^3
  +\tfrac{256}{27}c^3+\tfrac{192}{121}c^3\notag\\
 &+\tfrac32(e+U)^3-\tfrac{32}3 U^3
  +\tfrac{96}{49}e^3+\tfrac{96}{169}e^3\notag\\
 &+\tfrac{64}{27}c^3+\tfrac{32}{27}c^3+\tfrac{128}{75}c^3\notag\\
 &+\tfrac92 V^3+\tfrac38 V^3+\tfrac34 V^3+\tfrac{128}{147}V^3\notag\\
 &+15(z-b)^3+4\big((z-I)^3-(z-b)^3\big)
  +\tfrac{16}9(z-a)^3-(z-I)^3 .
  \label{eq:extra}
\end{align}
In the last line, for the positive quadratics, the unrestricted
contributions have \(L=6,3\). The even-rank increment is a
difference at \(L=6\). The last increment is a difference
at \(L=8,6\) and density \(1/2\).
All the differences we have counted are nonnegative. We can now
put the three contributions together. The resultants give
\(C_++C_-\), the samples give \(M\mathcal B\), and the powers
remaining after division give \(\rho_0\mathcal P_0\). Thus
\begin{equation}\label{eq:lower}
       \mathcal L\ \ge\
       C_++C_-+M\mathcal B+\rho_0\mathcal P_0+o(1).
\end{equation}

\section{The small column at a quadratic root}\label{sec:star}
We turn to the upper bound for the same determinant. There is
one family for which multiplying bounds for the individual
matrices would be particularly wasteful. At one root of each
quadratic in \(2^+\), the column points in the direction given
by the ratio of our two errors. We use this direction to
obtain a negative quadratic term in the log of the column norm.

In this section we work in the real embedding with \(\phi>1\).
The support of \(D\) gives, at any root of a modulus with
\(\abs{X}=\phi^{\sigma s}\),
\begin{equation}\label{eq:generic}
                   \lgp\norm{B_G(X)}\le289s^2/4+O(s+1).
\end{equation}
Indeed the sum of the absolute log radii in the product is
\(s^2/4+O(s+1)\). One of the two roots of each \(2^+\) modulus
has a considerably smaller bound.

\begin{lemma}\label{lem:star}
For \(r=4k+2\) and \(s=2k+1\) in \(2^+\), put
\(\beta_*=-x\), \(X_*=\tau^{k+1}\beta_*\).
Then \(X_*\) is a root and
\[
                    \lgp\norm{B_G(X_*)}\le-100s^2/4+O(s+1).
\]
For all sufficiently large \(s\) this column lies on the line
spanned by \((1,W(1/X_*))^t\).
\end{lemma}

\begin{proof}
To identify the direction it is useful to evaluate the error
series once away from the sample points. For \(\abs{y}<1\) put
\begin{align*}
 u_0(y)&=1,\qquad
 u_{i+1}(y)=xy\frac{(1-q^{i+1}y^{12})(1-q^{i+1}y^{14})}
                        {(1-q^{i+1})(1-q^{i+2}y^{28})}u_i(y),\\
 v_i(y)&=\frac{1-q^{i+1}y^{14}}{1-q^{i+2}y^{28}}u_i(y),\\
 A_*(y)&=\sum_{i\ge0}u_i(y),\qquad B_*(y)=xy^7\sum_{i\ge0}v_i(y).
\end{align*}
These series converge locally uniformly, since the multiplier in
the first recurrence tends locally uniformly to \(xy\).
At \(y=q^h\), the two series are precisely the errors for \(m=2h\)
divided by \(f_0(12h,h,2h)\). This follows by substituting Binet's
formula in \eqref{eq:f}, retaining the signs. The two initial
multipliers involving \(h\) are \((-1)^h\phi^{-2h-1}=xy\)
and \((-1)^h\phi^{-14h-1}=xy^7\). Thus \(B_*=A_* W\) near
zero. By the identity theorem on the disk,
\begin{equation}\label{eq:starline}
  (\chi A_*+\delta B_*)A_*(qy)
                  =(\alpha A_*+\beta B_*)B_*(qy),
\end{equation}
with the unmarked functions evaluated at \(y\).

At \(y=x\) abbreviate \(u_i(x),v_i(x)\) by \(u_i,v_i\).
Since \(x^{12}=q^6,\ x^{14}=-q^7,\ x^{28}=q^{14}\),
\[
 (1-q^{i+16})v_i=(1+q^{i+8})u_i,\qquad
 (1-q^{i+1})u_{i+1}=-q(1-q^{i+7})v_i .
\]
It follows, by multiplying out, that
\[
 (1-q^9)v_i-(1+q^8)u_i
     =-q^8\big((1-q^i)u_i-(1-q^{i+1})u_{i+1}\big).
\]
The right side sums to zero. All \(u_i\) are positive, so
\begin{equation}\label{eq:tel}
             \frac{B_*(x)}{A_*(x)}=x^8\frac{1+q^8}{1-q^9}.
\end{equation}
This value is also the ratio of the two entries in each column
of \(T(\beta_*)\). In fact the construction in Lemma~\ref{lem:step}
at \(\beta_*\), reducing by \(\phi^2=\phi+1\), gives
\[
 T(\beta_*)=54000000
 \mat{28662-17714\phi&-1598+986\phi\\
      514462-317955\phi&-28670+17719\phi}.
\]
Multiplying the bottom row by \(1-q^9\) and the top row by
\(x^8(1+q^8)\) gives equal rows.

Let \(y_i=xq^i\) and \(w_i=B_*(y_i)/A_*(y_i)\).
These quotients are defined. For \(i\ge1\) we have
\(\abs{y_i}\le1/3\), where the multiplier in the recurrence for
\(u_i(y)\) has absolute value at most
\[
            \frac29\,\frac{(1+1/54)^2}{(1-1/2)(1-1/54)}
              \le\frac{12}{25}.
\]
Hence \(\abs{A_*(y)-1}\le12/13\) on this smaller disk.
Since \(1/y_i=\tau^{i+1}\beta_*\), \eqref{eq:starline} gives
\[
 T(1/y_i)\vect1{w_i}=\lambda_i\vect1{w_{i+1}},\qquad
 \lambda_i=y_i^{-289}\big(\alpha(y_i)+\beta(y_i)w_i\big).
\]
The product of the factor in parentheses and
\(\delta(y_i)-\beta(y_i)w_{i+1}\) is \(\det D_\infty(y_i)\).
The second factor tends to \(\delta(0)\ne0\) as
\(w_i=W(y_i)\) eventually. Consequently
\(\abs{\lambda_i}\ll\abs{y_i}^{100}\), since \(389-289=100\).
Now \(X_*^2=-\tau^{r/2}\), and the two rightmost factors
in \(U_{H_s}^+(X_*)\) are \(T(\beta_*)T(\beta_*/\tau)\).
The left one is singular by \eqref{eq:step}, so the right one
is invertible by uniqueness of the singular step. Their image
is the line in \eqref{eq:tel}. The chosen column is nonzero
by construction. The other \(k\) factors contribute at most
\(-100\sum_{i<k}(2i+1)+O(k+1)=-100k^2+O(k+1)\)
in the log. This proves both assertions.
\end{proof}

\section{Bounding the determinant at the two embeddings}\label{sec:upper}
The determinant in \eqref{eq:lower} was formed using coefficients
of remainders. To use Lemma~\ref{lem:star} we want their values
at the roots instead. Replace each set of coefficients by these
values. This multiplies the determinant by Vandermonde factors.
Within a single modulus all roots have the same modulus, and
distinct arguments differ by fixed roots of unity. Thus the change
in \(\mathcal L\) is \(o(1)\). We estimate each determinant in
absolute value, allowing complex roots.

In the first embedding use \(A^\vee\) at positive roots and at the
samples, removing \(X^N\) at each such point. In the second the
corresponding argument is \(X^{-1}\). Since
\((X^{-1})^k=X^{-N}X^{N-k}\), we can take out \(X^{-N}\)
and reflect each selected degree \(k\) to \(N-k\) on the same
polynomial. This exchanges the Taylor lists. The direction at
a root is unchanged up to a scalar, since
\(\overline T(1/X)=q^7T(X)\) by \eqref{eq:reciprocal} and
\(t_G\) is rational. The sample columns \(Z_m\) are also rational.
We can therefore use the first convention on the reflected
selection. In particular we have no freedom to choose a better
minor at the second embedding.

In \(\mathcal L\) we average the two logs after dividing each
by \(n^3\). The factors we have taken out contribute
\begin{equation}\label{eq:shift}
       \tfrac R4(S+W_++W_-)+o(1)
\end{equation}
in \(\mathcal L\). To see this, take a row at \(X\).
At the second embedding, reversing the degrees gives \(X^{-N}\).
For a positive root or a sample the next reversal contributes
\(X^N\), so these factors cancel. For a negative root only
\(X^{-N}\) occurs and its log is \(Ns\). At the first embedding
we get \(Ns\) for a positive root and \(Nm\) for a sample.
Finally \(N/n\to R/2\). The constant multipliers on the matrices cost
\(O(n)\) per row.

Work at one embedding with this orientation. The common contribution
from \eqref{eq:generic}, before applying Lemma~\ref{lem:star}, is
\begin{equation}\label{eq:quad}
                 \frac{289}{12}\sum_\lambda h_\lambda z_\lambda^3
\end{equation}
in units of \(n^3\). We will use the log in these units for
determinants, and in units of \(n^2\) for individual entries.
Bounds may include \(o(1)\) in these units, uniformly in the
indices. There are \(O(n)\) rows with at most \(O(n)\) choices
in each row expansion. All expansions, including the permutation
sum for a determinant, therefore have log cost \(O(n\log n)\)
apart from the sizes of the entries. A term with two proportional
rows can be discarded before expanding by permutations.

\subsection{Two orders for the positive roots and samples}
The first \(J\) Taylor equations have a second use here.
Subtracting multiples of these rows from an evaluation removes
the beginning of its Taylor expansion without changing the
determinant. Which coefficients are left depends on the direction
of the column at that point. We use two lists because we
can expand the part in the direction of the remainders using
the convergent series \(W\). Write
\(B=A^\vee_1,\ C=A^\vee_0+W A^\vee_1\), and denote their
coefficient rows by \(B_i,C_i\).
The first \(J\) rows \(C_i\) are already present. For a
positive root \(X\) outside the distinguished set, put \(y=1/X\).
After division by the size in \eqref{eq:generic} the row has the
form
\[
                    u A^\vee_0(y)+v' A^\vee_1(y)
\]
with bounded coefficients. Subtract \(u\sum_{i<J}y^i C_i\).
The remaining row is a sum of multiples of \(B_i\), \(0\le i<J\),
and a residual row. The coefficient of \(B_i\) is
\[
               y^i\left(v'-u\sum_{k<J-i} W_k y^k\right),
               \qquad W_k=[y^k]W(y).
\]
This has log at most \(-is+O(n)\), and all residual entries have
log at most \(-Js+O(n)\). These estimates use ordinary unscaled
logs in the two displayed orders of magnitude.

For the distinguished root of Lemma~\ref{lem:star}, use instead
\(C(y)\), multiply by the first entry of the column, and subtract
the first \(J\) coefficients as before. This gives multiples of
\(C_{J+i}\), \(0\le i<J\), with a residual at \(i=J\).
The log bound for these rows, relative to \eqref{eq:generic},
is now
\[
                   -389s^2/4-(J+i)s+O(n).
\]
Indeed on a sufficiently small disk the geometric coefficient
bound in \eqref{eq:coeff} bounds the tail starting at \(2J\)
by \(\phi^{O(n)}\abs{y}^{2J}\) on every monomial column.
For either kind of positive root with bounded \(s\) we take the
whole row as the residual. The loss of the displayed decay then
costs only \(O(n)\) in the log. We call the two types of expansion the
\(B\) and \(C\) expansions, and \(i\) the depth in its own list.

At a sample use
\[
                 Z_m=K_m\big((u-v\xi)Q_m+v E_m\big).
\]
Expand the first summand by \(B\) and the second by \(C\),
using the exact ratio in Section~\ref{sec:equations}.
Apart from the common \(\lgp v\) and depth term \(-im\),
the two upper bounds in units of \(n^2\), with \(t=m/n\), are
\[
        b_B(t)=Ht^2-H-E-j,\qquad b_C(t)=-Et^2-jt .
\]
This uses \eqref{eq:scale}. The first \(J\) Taylor rows have
entries of log size \(O(n)\). No other use of these rows has
been made in this expansion except addition of their multiples.

For example, if a sample and a root both supply a multiple of
\(B_0\), that determinant is zero. Thus the explicit depths
within each list must be distinct, even when we take the
samples and roots together.
Since \(D_++M<j\), we may assign unused smaller depths to the
residuals for an upper bound. The least loss assigns depths
\(0,1,\ldots\) in order of decreasing radius in each list.
All samples precede all roots. Write \(pn\) for the number of
samples assigned to \(B\). For the following formulas we may take
a subsequence on which the normalized count tends to \(p\),
\(0\le p\le M\). Equivalently, the formulas hold with a uniform
\(o(1)\) on the mesh of attainable counts.

Relative to the maximum of the two scalar bounds at every sample,
the loss in assigning the types is at least \(C_0(p-r_0/2)^2\),
where \(C_0=2f(H+E)+j\).
In fact \(b_B-b_C\) vanishes at \(1\) with derivative at least
\(C_0\) throughout. The largest sample indices can be assigned
to \(B\) even including their depths. Exchanging a \(B\)-term
at \(t\) with a \(C\)-term at \(t'>t\), moving their depths with
them, improves the upper bound by at least
\((C_0-M-o(1))(t'-t)>0\). Thus the claimed loss follows by
integrating over a length \(2\abs{p-r_0/2}\) with density \(1/2\).
The integral of the maximum itself, with this density, is
\(M(-E-j+L_0)\), where
\[
 L_0=\frac{l^2(E(1-l/3)+j/2)+r_0^2H(1+r_0/3)}{l+r_0}.
\]
The two ordered sample blocks have depth loss
\begin{align*}
 &\int_0^p t(g-2t)\,dt+\int_0^{M-p}t(g-2p-2t)\,dt\\
 &\hspace{12mm}=\tfrac f2(p^2+(M-p)^2)+A_0(p),\qquad
 A_0(p)=Mp^2-\tfrac23p^3+\tfrac13(M-p)^3 .
\end{align*}

For the roots the two tail counts, in units of \(n\), are
\(m_C(t)=(z-t)_+/2,\ m_B=m_+-m_C\).
A decreasing list of radii with tail count \(m\) has limiting
depth loss \(\frac12\int_0^\infty m(t)^2\,dt\), by summing
\(0+1+\cdots+(k-1)\) at a level with \(k\) roots above it.
The samples displace the roots in the two lists by \(pn\) and
\((M-p)n+o(n)\) depths. Thus the total depth loss for roots is
\[
 \frac12\int_0^\infty m_+^2-\int_0^\infty m_Bm_C
      +p(W_+-z^2/2)+Mz^2/4 .
\]
Since \(z\) is the largest positive cutoff, the mixed integral is
\[
 \int_0^\infty m_Bm_C
       =\tfrac12\left(zW_+-\tfrac16\sum_{\lambda+}
                             h_\lambda z_\lambda^3-\tfrac16 z^3\right).
\]
Including the additional \(389s^2/4+Js\) in the distinguished
rows gives the net constant
\begin{equation}\label{eq:starcost}
              T_*=\tfrac{389}{24}z^3+(j+M)z^2/4
                       -\int_0^\infty m_Bm_C .
\end{equation}

To remove the dependence on \(p\), set
\begin{align*}
 W'&=W_+-z^2/2,\qquad p_0=\frac{fM-W'+C_0r_0}{2(C_0+f)},\\
 T_0&=\tfrac f2(p_0^2+(M-p_0)^2)+p_0W'+C_0(p_0-r_0/2)^2,\\
 T_1&=A_0(p_0)-\frac{((M-p_0)(3p_0-M))^2}{4(C_0+f-3M)} .
\end{align*}
The quadratic in \(T_0\) is minimized at \(p_0\).
Since \(A_0''(p)=4M-6p\ge-6M\), expansion about \(p_0\)
and completion of the square give the lower bound \(T_0+T_1\)
for the quadratic plus \(A_0(p)\).
Consequently the contribution beyond \eqref{eq:shift} and
\eqref{eq:quad} from the positive roots and samples is at most
\begin{equation}\label{eq:positive}
 M\left(\frac{H+E+j}{\nu}-E-j+L_0\right)
 -\frac12\int_0^\infty m_+^2-T_*-T_0-T_1+o(1).
\end{equation}

\subsection{The other Taylor series}\label{sec:other}
At the other end we cannot use convergence of \(W\).
The bound for the coefficient of degree \(k\) in \(\overline W\)
is \(\phi^{k^2/389+O(k+1)}\). At a point of absolute value
\(\phi^{-s}\) the exponent in the resulting estimate for the
\(k\)-th term is \(k^2/389-ks+O(k+1)\). The quadratic part is
smallest at \(k=389s/2\). We stop there and estimate what is
left using the matrix recurrence.

Let \(P_s\) be the part of \(\overline W\) of degree strictly
below \(k(s)=\floor{389s/2}\). At a negative root \(y\) of
absolute value \(\phi^{-s}\) we claim
\begin{equation}\label{eq:trunc}
 \lgp\norm{(-P_s(y),1)U^-_{H_s}(y)}
                       \le(289-389)s^2/4+O(s+1).
\end{equation}
In the proof let \(a_1,b_1,c_1\) be the coefficientwise
conjugates of \(a_0,b_0,c_0\). By reciprocity the first matrix,
divided by \(T_{22}(y)\), is
\[
              M(y)=\mat{1&-c_1\\ a_1&b_1-a_1c_1}.
\]
Take \(C\) so that \(\lgp\abs{\overline W_i}\le
 i^2/389+C(i+1)\) in \eqref{eq:coeff}. On
\(\abs{z}\le\phi^{-s/2-C_1}\), for \(j'=0,1\) and
\(i<k(s-2j')\), we have
\[
 \lgp\abs{\overline W_i(\tau^{j'}z)^i}
 \le i(i/389-s/2+2j'-C_1)+C(i+1)
 \le C-i
\]
if \(C_1\ge C+2\). Thus \(P_s(z),P_{s-2}(\tau z)\) are bounded
on this disk. Since \(c_1(0)=0\), the denominator in the
following expression stays bounded away from zero. For large \(s\)
the function
\[
   a_1(z)+\frac{b_1(z)P_{s-2}(\tau z)}
                   {1-c_1(z)P_{s-2}(\tau z)}-P_s(z)
\]
is bounded there and vanishes to order at least \(k(s)\), by
\eqref{eq:jet} and \(k(s-2)=k(s)-389\). Thus at \(y\) it has
log at most \(-389s^2/4+O(s+1)\), by the maximum principle
after division by \(z^{k(s)}\). Multiplying out, we get
\[
 (-P_s(y),1)M(y)=\frac{b_1(y)}{1-c_1(y)P_{s-2}(\tau y)}
       (-P_{s-2}(\tau y),1)+\text{an error of the same order}.
\]
The scalar has log at most \(-389s+O(1)\). Up to any step \(r\)
the loss at the error term is at least
\[
      389\sum_{i<r}(s-2i)+389(s-2r)^2/4
                   =389s^2/4+389r
\]
apart from \(O(s+1)\). The remaining normalized matrices are
bounded individually. Stop at a fixed annulus and use the last
bounded number of matrices without normalization. The factors
\(T_{22}\) removed contribute at most \(289s^2/4+O(s+1)\).
This proves \eqref{eq:trunc}, also for bounded \(s\) after
increasing the implied constant.

\subsection{Counting coefficients and evaluations together}\label{sec:negative}
The truncation just made depends on the radius. We have to
allow for the fact that two evaluations with different radii
can still use the same Taylor coefficient. Write \(R_i^-\)
for the coefficient row of degree \(i\) in
\(A_0+\overline W A_1\). We estimate the \(J\) rows \(R_i^-\)
of the system and all the negative evaluations together, on
any choice of columns. Put
\[
\begin{split}
 a_*&=389/2,\quad b_*(u)=\tfrac12(j+m_-(u)-a_*u)_+,\quad
 i_*(u)=b_*(u)+a_*u,\\
 \mathcal V(t)&=\int_0^\infty(b_*(u)-t)_+\,du,\qquad
 \mathcal D(t)=\int_0^\infty(t-i_*(u))_+\,du .
\end{split}
\]
The function \(i_*\) is increasing, since the negative lists have
total density \(30<a_*\). The reason for using two functions
\(\mathcal D,\mathcal V\) is that the coefficient of \(X^k\)
in \(A_1\) contributes the coefficient of degree \(i-k\) of
\(\overline W\) to \(R_i^-\) when \(k\le i\). We can split
its quadratic bound into a part depending only on the row and
one depending only on the column. Indeed, since
\(i_*(u)-b_*(u)=a_*u\), we have
\begin{equation}\label{eq:weights}
        \mathcal D(t)+\mathcal V(h')\ge
          \int_0^\infty(t-h'-a_*u)_+\,du=(t-h')_+^2/389 .
\end{equation}
In the negative block alone, multiply entries in the column
of \(X^k\) in \(A_1\) by \(\phi^{-n^2\mathcal V(k/n)}\).
In each determinant term we need only restore the factors for
columns used by this block. For now we allow the cost of all
\(A_1\) columns, at most
\(\int_0^\infty\mathcal V(t)\,dt=\frac12\int_0^\infty b_*^2\).
We recover the unused part in Section~\ref{sec:overlap}.
By \eqref{eq:weights} the entries of \(R_i^-\) after scaling
have log at most \(\mathcal D(i/n)+O(1/n)\) in units of \(n^2\).

At a root of radius parameter \(s=nv\), remove
\(\phi^{289s^2/4}\) and write the row as
\(\gamma_0 A_0(y)+\gamma_1 A_1(y)\).
The two scalars have log at most \(O(n)\) before normalization
of the log, and \(\gamma_1-\gamma_0 P_s(y)\) has log at most
\(-389s^2/4+O(n)\) by \eqref{eq:trunc}. Put
\(I_v=\floor{ni_*(v)}\). Expand the row as
\begin{equation}\label{eq:residual}
         \gamma_0 \sum_{i<I_v}y^i R_i^-+\text{a residual row}.
\end{equation}
The scaled residual entries have log at most
\[
                      \mathcal D(i_*(v))-vi_*(v)+O(1/n).
\]
Indeed this is immediate in \(A_0\), and also in \(A_1\)
for \(k\ge I_v\). In the latter case the entry before scaling
is \(\gamma_1 y^k\). For \(k<I_v\) put \(b'=I_v-k\) and
\(K'=k(s)\). Up to the factor \(y^k\) the entry is
\[
  \gamma_1-\gamma_0 P_s(y)+
  \gamma_0\left(\sum_{0\le l'<K'}-\sum_{0\le l'<b'}\right)
                     \overline W_{l'}y^{l'} .
\]
For \(b'\le K'\) the difference of sums runs from \(b'\)
to \(K'-1\). For \(b'>K'\) it is the negative of the sum
from \(K'\) to \(b'-1\). In either case the quantity
\[
           (l')^2/389-sl'
                =(l'-389s/2)^2/389-389s^2/4
\]
on these indices is at most \((b')^2/389-sb'+O(1)\),
since \(K'\) is within one of the minimizer. The first
difference satisfies the same bound with \(O(n)\) in place
of \(O(1)\) by \eqref{eq:trunc}. Multiplying back by \(y^k\),
we get the bound
\[
    -vi_*(v)+(i_*(v)-k/n)^2/389+O(1/n)
\]
before column scaling, in units of \(n^2\). Subtract
\(\mathcal V(k/n)\) and apply \eqref{eq:weights}.

For a term using \(R_i^-\), write \(t=i/n\). Its upper estimate is
\[
            \mathcal D(t)-vt=-\int_0^v\min(t,i_*(u))\,du
\]
up to \(O(1/n)\), since \(t\le i_*(v)\).
For the residual take \(t=+\infty\) in the integral.
No finite depth can be used twice and all depths below \(J\)
are taken by the Taylor rows. Thus at level \(u\), where
\(nm_-(u)+O(1)\) roots have \(v>u\), the sum of the integrands
divided by \(n\) is at least
\(\int_0^{m_-(u)}\min(j+t,i_*(u))\,dt+o(1)\).
All counts are uniform by periodicity of the lists.
Add the Taylor cost
\(\int_0^j\mathcal D(t)\,dt=\tfrac12\int_0^\infty(j-i_*(u))_+^2\,du\)
and the cost of restoring the columns. The resulting estimate is
\begin{align*}
 &\tfrac12\int_0^\infty\big(b_*^2+(j+m_- - i_*)_+^2
                                  -(j+m_-)^2+j^2\big)\,du\\
 &\hspace{12mm}=-jW_--\tfrac12\int_0^\infty m_-^2\,du
           +\tfrac14\int_0^\infty(j+m_-(u)-a_*u)_+^2\,du .
\end{align*}
The last term is
\begin{equation}\label{eq:negterm}
                  \frac{(j+D_-)^3}{12(a_*+30)}
\end{equation}
since \((j+D_-)/(a_*+30)<\min(c,e,V)\).

\subsection{The cost of using distinct columns}\label{sec:overlap}
So far we have excluded repeated coefficient rows within each
expansion. We have yet to use the fact that the two expansions
draw on the same columns. For instance, the coefficient of
\(X^k\) in \(A_0\) is also the coefficient of \(y^{N-k}\)
in \(A_0^\vee\). If one expansion uses that column, the other
has to do without it.

We apply the two restrictions in this order. First expand by
rows and discard determinants with repeated coefficient rows.
In each remaining determinant we change only the first \(J\)
convergent Taylor rows, which are always present. Now expand
by permutations, keeping track of the column used by each
of these rows. The scaling of the negative block does not
apply to these \(J\) rows.

Put
\[
 \beta_0=(j+D_-)/2,\qquad \kappa=a_*+30,\qquad
 h=(j-D_+-M)/2 .
\]
Our parameters give \(0<h<\beta_0<\min(j,R/2)\) and
\(h<2a_*\beta_0/\kappa\).
Measure degrees from zero, in units of \(n\). A column is low
if its degree is below \(\beta_0\), and high otherwise. There
are two possible columns at each degree, one in each polynomial.

The negative block has \(2\beta_0 n+O(1)\) rows, just enough
to use all the low columns. Each low column taken by a convergent
Taylor row therefore forces a high column into the negative block,
up to a bounded error in the count. We estimate both effects.

\paragraph{High columns in the negative block.}
Suppose a nonzero permutation term uses \(xn\) high columns in
the block of Section~\ref{sec:negative}. For an entry of
\(R_i^-\) at degree \(t=k/n\), put \(s'=i/n\).
We have \(t\le s'\). At any level \(u\) the inequality
\[
 (s'-t-a_*u)_+\le
 (s'-i_*(u))_++(b_*(u)-t)_+-(t-i_*(u))_+
\]
follows by taking the positive part of a sum if \(t\le i_*(u)\).
If \(t>i_*(u)\) the right side is \(s'-t\).
Compared with \eqref{eq:weights} this saves
\begin{equation}\label{eq:high}
                \int_0^v (t-i_*(u))_+\,du ,
\end{equation}
where we may take \(v=\infty\) for the coefficient rows.
For a residual at radius \(nv\) use \(s'=i_*(v)\).
When \(k<I_v\) the preceding estimate for the entry before
scaling gives the same saving. Indeed \(t<i_*(v)\), so
\((t-i_*(u))_+=0\) for \(u\ge v\). For \(k\ge I_v\) the direct
bound is \(-vt+O(1/n)\), and the difference is
\[
        \mathcal D(i_*(v))+v(t-i_*(v))
           =\int_0^v(t-i_*(u))_+\,du+O(1/n)
\]
since \(t\ge i_*(v)-1/n\).

On \(0\le u\le2\beta_0/\kappa\),
\[
 b_*(u)=\beta_0-\kappa u/2,\qquad
 i_*(u)=\beta_0+(a_*-30)u/2 .
\]
At level \(u\) at most \(30un+O(1)\) entries are lost to
the restriction \(v\le u\) for residuals. At most another
\((a_*-30)un+O(1)\) high columns fall below \(i_*(u)\).
Filling the smallest remaining degrees first, the sum of the
integrands in \eqref{eq:high} divided by \(n\) is at least
\((x-a_*u)_+^2/4+o(1)\), since each degree occurs at most twice.
The integral of the main term over this range is
\[
         \frac{x^3-(x-2a_*\beta_0/\kappa)_+^3}{12a_*}.
\]
Thus we save at least
\begin{equation}\label{eq:neghigh}
         \frac{\min(x,2a_*\beta_0/\kappa)^3}{2334}+o(1)
\end{equation}
since \(12a_*=2334\).

\paragraph{Low columns omitted by the negative block.}
The block has \(2\beta_0 n+O(1)\) rows, so it omits
\(xn+O(1)\) low columns, counting also columns outside the minor.
For each omitted column of degree \(s'<\beta_0\) we save
\((\beta_0-s')^2/\kappa\) in entry units. Indeed for the
\(A_1\) column this is precisely the unused scaling cost
\(\mathcal V(s')\). For \(A_0\), use the Taylor row at degree
\(s'\), which is present since \(\beta_0<j\). It has to use
an \(A_1\) column of degree \(t\le s'\), since its only
\(A_0\) entry is in the omitted column. The row allowance
\(\mathcal D(s')\) is zero. After scaling we save at least
\[
   \mathcal V(t)-(s'-t)^2/(2a_*)
       \ \ge\ (\beta_0-s')^2/\kappa
\]
up to \(O(1/n)\), by \(\kappa<2a_*\). These matched columns
are low and distinct, and none is itself omitted. Thus in each
nonzero permutation term the savings are disjoint. An omitted
\(A_1\) column leaves its scaling cost unused. An omitted
\(A_0\) column saves on the entry used by its Taylor row.
The estimate \eqref{eq:high} applies only to high columns
used by the negative block.

\paragraph{Decay of the convergent coefficients.}
We replace the first \(J\) rows \(C_i\) by rows for which
there is a useful bound at every degree. In the notation of
\eqref{eq:jet} solve
\[
 \vect{Q_\infty(y)}{P_\infty(y)}
 =\frac1{\delta(0)}
 \mat{\delta(y)&-\beta(y)\\ -\chi(y)&\alpha(y)}
 \vect{Q_\infty(qy)}{P_\infty(qy)},\qquad
 \vect{Q_\infty(0)}{P_\infty(0)}=\vect{1}{0} .
\]
The constant matrix is \(\operatorname{diag}(1,0)\), so
recursion determines the series uniquely. In degree \(k>0\)
one divides the first component by \(1-q^k\), bounded away
from zero. By uniqueness in \eqref{eq:jet},
\(P_\infty=Q_\infty W\). Both coefficients in degree \(k\)
have log absolute value at most
\[
                            -k^2/578+O(k+1).
\]
In fact each uses only degrees \(i<k\) with \(k-i\le578\),
multiplied by \(q^i\) and fixed coefficients. The estimate
follows by induction since \(i^2/578+2i\ge k^2/578-578\).

Replace \(C_i\), \(0\le i<J\), by the coefficient of \(y^i\)
in \(Q_\infty A_0^\vee+P_\infty A_1^\vee\). This operation
is unit triangular. On a column of reversed degree \(k'\)
the entry is zero for \(k'>i\) and otherwise has log at most
\(-(i-k')^2/578+O(n)\) in unscaled base-\(\phi\) logarithms.

\paragraph{The column used by each Taylor row.}
Put \(K'=\ceil{\beta_0 n}\), \(L'=N-K'+1\).
There are \(hn+O(1)\) rows with \(L'\le i<J\), since \(N=Rn/2+O(1)\).
Dropping the first two of these rows does not change the leading
term. A row at offset \(s=i-L'\) uses one column of degree \(k\).
Continue with unscaled logs and put
\(P=578,\ \Lambda_0=P+\kappa=802.5\).

If \(k<K'\), put \(y=K'-1-k\). The reversed degree is \(L'+y\).
The negative block omits this column, so the two estimates just
proved save, up to \(O(n)\),
\[
              \frac{(s-y)_+^2}{P}+\frac{y^2}{\kappa}
                    \ \ge\ \frac{s^2}{\Lambda_0}.
\]
Indeed \(\beta_0 n-k\ge y\). Distinct rows use distinct columns,
so each omitted column is charged at most once.

If \(k\ge K'\), put \(b=k-K'\). The reversed degree is \(L'-1-b\).
The saving from the Taylor row alone is
\[
 \frac{(s+b+1)^2}{P}
   =\frac{s^2}{\Lambda_0}
      +\left(\frac1P-\frac1{\Lambda_0}\right)s^2
      +\frac{2s(b+1)+(b+1)^2}{P}.
\]
Thus all the rows together give \(h^3n^3/(3\Lambda_0)+O(n^2)\)
from the common first term.

Let \(m\) of the rows use \(k\ge K'\). On these rows the offsets
\(s\) are distinct and each \(b\) occurs at most twice. Hence
\[
 \sum s^2\ge m^3/3-O(n^2),\qquad
 \sum(b+1)^2\ge m^3/12-O(n^2).
\]
For the second inequality give the two columns at \(b\) the
labels \(2b,2b+1\). In increasing order the \(i\)-th label is
at least \(i-1\), so the corresponding \(b+1\) is at least
\(i/2\). Summing the squares gives the stated bound.

The mixed term needs a little care since large \(s\) could be
paired with small \(b\). On \emph{any} \(w\) of the rows the
same argument gives \(\sum(b+1)\ge w^2/4\). At least \(m-u-1\)
offsets exceed \(u\), so
\[
 \sum s(b+1)\ge\sum_{u=0}^{m-1}\ \sum_{s>u}(b+1)
              \ge\sum_{u=0}^{m-1}\frac{(m-1-u)^2}{4}
              =m^3/12+O(n^2).
\]

Write \(v=m/n\). The negative block omits at least
\((h-v)n+O(1)\) low columns. Thus \(x\ge h-v+O(1/n)\).
Since \(h<2a_*\beta_0/\kappa\), the same lower bound applies
to the minimum in \eqref{eq:neghigh}. Returning to determinant
units, the saving at each embedding is at least
\[
 \frac{h^3}{3\Lambda_0}+\frac{(h-v)^3}{2334}
       +\left(\frac7{12P}-\frac1{3\Lambda_0}\right)v^3+o(1)
       \ \ge\ \frac{h^3}{1851}+o(1).
\]
Indeed we may replace \(v\) by \(\min(v,h)\) at a cost of \(o(1)\).
The last two cubic coefficients exceed \(1/48.32^2\) and
\(1/41.04^2\), respectively. Use
\(a^3/r^2+b^3/s^2\ge(a+b)^3/(r+s)^2\)
for \(a,b\ge0,\ r,s>0\), and
\(1/(3\Lambda_0)+1/89.36^2>1/1850\).

\section{The numerical comparison}\label{sec:numbers}
We now have two estimates for \(\mathcal L\). For the upper
bound add \eqref{eq:shift}, \eqref{eq:quad}, \eqref{eq:positive}
and the negative estimate ending in \eqref{eq:negterm}, then
subtract \(h^3/1851\). We save this much at each embedding,
so averaging preserves the full saving.

Subtract the lower bound \eqref{eq:lower}. By \eqref{eq:within}
the two integrals of \(m_\sigma^2\) cancel exactly. The
divisibility at the samples and the extra powers in the
remainders enter with minus signs. Letting the exceptional
denominators tend to infinity would therefore give
\begin{equation}\label{eq:energy}
\begin{split}
 0\le \mathcal E={}&\tfrac R4(S+W_++W_-)
     +\tfrac{289}{12}\sum_\lambda h_\lambda z_\lambda^3
     -\tfrac12 D_+W_+-(j+D_-/2)W_-\\
 &+\frac{(j+D_-)^3}{12(389/2+30)}
      -\rho_0\mathcal P_0-T_*-T_0-T_1-\frac{h^3}{1851}\\
 &+M\left((H+E+j)/\nu-E-j+L_0-\mathcal B\right).
\end{split}
\end{equation}

The parameters, multiplied by \(10^9\), are
\[
\begin{array}{ccc@{\qquad}rrrr}
 j&l&r_0&a&b&c&e\\\hline
 182147687&622779&353368&819497&1075950&1949154&2245454\\[3pt]
 &&&U&V&z&I\\
 \cline{4-7}
 &&&1017271&2546773&2932688&830866
\end{array}
\]
They give \(D_+=0.145254934,\ D_-=0.060855058,\ R=0.5708934395\).
In particular \(0<M,\ D_++M<j,\ R<1\).
For the lists and the two Taylor estimates we use
\[
\begin{gathered}
 0<a\le I\le b<z\le4a,\quad 0<U\le\min(b,c),\quad
 2a\le c\le\min(9I,5U),\\
 e\le7I,\quad 5U\le3e\le13U,\quad V\le\min(8a,7U),\\
 S>W_++W_-,\qquad (j+D_-)/\kappa<\min(c,e,V),\\
 C_0>M,\quad 0<p_0<M,\quad C_0+f>3M,\quad
 0<h<\beta_0<\min(j,R/2),\quad h<2a_*\beta_0/\kappa .
\end{gathered}
\]
These follow by substitution.

It remains to put a lower bound on the sample contribution
\(\mathcal B=\mathcal B_0+\mathcal B_1\). For \(\mathcal B_0\)
we choose the widths in \eqref{eq:ranks} so that a sample never
uses the same rank twice. We do the calculation with rational
numbers, rounding the contributions down. Form all the entries of
Table~\ref{tab:layers} with \(0<\eta=\ell/k<1536\), in
increasing order of \(\eta\), putting the negative sign first
in a tie. Let \(d_0\) be the distance from \(\eta\) in direction
\(\sigma\) to the next distinct point of the grids
\(\ZZ/6,\ZZ/7,\ZZ/8\). For \(2^+\) omit \(\ZZ/7\), so \(d_0=1/8\).
With \(\theta=1-10^{-10}\), take the provisional width
\[
        y'=\min\left(z_\lambda,
              \frac{\theta f d_0}{\eta+\max(0,\sigma)d_0}\right).
\]
Set \(y=y'\), except for a negative entry immediately preceded
in this order by a positive entry at \(\eta'<\eta\) of provisional
width \(y''\). Then use
\[
       y=\min\left(y',\max\left(0,
               \frac{\theta f(\eta-\eta')-\eta y''}{\eta'}\right)\right).
\]
Omit entries with zero width. Put \(Y=\min(z_\lambda,gy/f)\).
Check \(0<y\le Y\le z_\lambda,\ fY\le gy\), and
\[
                y\eta<d_0\min(f,f-\sigma y).
\]
Take the open interval between \(f/\eta\) and
\((f-\sigma y)/\eta\) for each entry. Check that each upper
endpoint lies below the preceding lower endpoint, allowing equality
only for the two sides of the same center at slope one.
These tests suffice for the whole sample interval. Indeed let
\(y_\eta(t)\) be affine in \(t\) with endpoint values \(y,Y\)
at \(f,g\). Then \(y_\eta(t)/t\le y/f\). The intervals after
division by \(t\) only shrink, and the strict distance inequality
persists.

For each retained entry add
\[
  \frac{\rho_0}{c_\lambda\eta^2}\,y(f+g-\sigma y),
   \qquad
  \frac{\rho_0}{c_\lambda\eta^2}\,(Y-y)
                     \frac{f+2g-\sigma(2y+Y)}3 ,
\]
rounding each down separately to a multiple of \(10^{-30}\).
Before rounding, their sum is the integral in \eqref{eq:mass}
with its factor, by integration of a quadratic.
Two different preceding entries matter here. In computing \(y\)
we use the preceding entry of the full list, with its provisional
width \(y'\), even if that entry was shortened or omitted.
In comparing endpoints we use the preceding \emph{retained}
interval. Write \(P,Q\) for the two summands just displayed.
\[
\begin{array}{l}
 N_0\gets0,\quad S_0'\gets0,\quad \mathrm{prev}\gets\varnothing\\
 \text{for each entry in the order above}\\
 \qquad\text{compute }y'\text{ and then }y\text{ using }\mathrm{prev}\\
 \qquad\mathrm{prev}\gets(\eta,\sigma,y')\\
 \qquad\text{if }y>0\text{ then}\\
 \qquad\qquad\text{compute }Y,\ P,\ Q\text{ and check the endpoints}\\
 \qquad\qquad N_0\gets N_0+1,\quad
       S_0'\gets S_0'+\floor{10^{30}P}+\floor{10^{30}Q}.
\end{array}
\]
There are \(8704\) retained entries. The sum of the rounded
terms multiplied by \(10^{30}\) is
\[
                    92430433679483580157489143807 .
\]
For \eqref{eq:massplus}, use all integers \(h\) between \(0\)
and \(511\) inclusive. Write \(L_f,L_g,U_f,U_g\) for the endpoint
values of the two affine functions. When \(L_f<U_f,\ L_g<U_g\)
add
\[
 \floor{\frac{10^{30}\rho_0}{3}
       \left(U_f^2+U_fU_g+U_g^2-L_f^2-L_fL_g-L_g^2\right)} .
\]
The \(462\) nonempty intervals have \(50\le h\le511\).
The sums for even and odd \(h\), respectively, are
\[
   1385067853669480464277960,\qquad 1279200784946893661298750 .
\]
Adding these and rounding the first term down once more gives
\[
 \mathcal B\ \ge\ 0.0924304336794835+
                \frac{2664268638616374125576710}{10^{30}} .
\]
Since \(M>0\), substituting this lower bound for \(\mathcal B\)
can only increase the right side of \eqref{eq:energy}. With
\(\nu=\testexp\), write the resulting rational number as
\(P'/Q'\), \(Q'>0\). Integer arithmetic gives
\[
                  -26Q'<10^{13}P'<-25Q'.
\]
Thus even with the rounded lower bound the right side lies
between \(-2.6\cdot10^{-12}\) and \(-2.5\cdot10^{-12}\).
This contradicts \eqref{eq:energy}. Thus \(\mu(\xi)\le\nu<\bound\).
For all sufficiently large \(b\) and every \(a\in\ZZ\), irrationality
gives \(\abs{\xi-a/b}\ge b^{-\nu}>b^{-\bound}\), as claimed.

\section*{Formalization and acknowledgments}
The accompanying Lean formalization proves both conclusions of
Theorem~\ref{thm:main}. It allows unreduced fractions in the
definition of the exponent. This gives the same exponent here.
For positive exponents, reducing a fraction preserves the strict
upper bound for the error. Since \(\xi\) is irrational, fractions
converging to it cannot have bounded reduced denominators.
The polynomial identities and the final numerical comparison
can also be checked separately in exact arithmetic.

The interpolation and the normalization of the series come from
\cite{first}. The formal proof uses an adaptation of OpenAI's Lean proof of
the Cauchy--Binet formula \cite{cb}. OpenAI Astra and Sol models
assisted substantially with mathematical development, Lean
formalization, manuscript preparation, and review. Gemini 4 Neon
assisted with the historical comparison.

\end{document}